%% file: paper.tex
\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{95c264a8c26a5626eec81ffa9e29ea3fb41bf12070b348bb6f7a911631bdd526}

\newcommand{\N}{\mathbb N}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Zm}[1]{\mathbb Z/#1}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\pos}[1]{(#1)_{+}}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\tr}{^{\top}}
\newcommand{\Bst}{B_{*}}
\newcommand{\Rst}{R_{*}}
\newcommand{\smin}{s_{\min}}
\newcommand{\Ent}{\mathcal E}
\newcommand{\Hyp}[1]{\mathcal H(#1)}
\DeclareMathOperator{\GL}{GL}

\title{Spectral information inequalities for uniform edges of biregular graphs and a shape gap on unbalanced expanders}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Spectral information inequalities for uniform edges}

\hypersetup{
  pdftitle={Spectral information inequalities for uniform edges of biregular graphs and a shape gap on unbalanced expanders},
  pdfauthor={Yifeng Li},
  pdfsubject={Let (X,Y) be a uniformly random edge of a finite biregular bipartite graph with degrees d1, d2, and let lambda1 >= lambda2 be the two largest singular values of its biadjacency matrix, counted with multiplicity and padded with zeros. We prove that for all random variables A, B on the same finite probability space the Ingleton deficit I(X;Y) - I(X;Y|A) - I(X;Y|B) - I(A;B) is at most log max(1, lambda2\textasciicircum 2/lambda1) + 144/5 nats, without a lower bound on I(X;Y). Replacing lambda1 by max(d1,d2) fails even after adding C log H(X,Y,A,B) + D, for arbitrary fixed reals C, D, on examples with arbitrarily large mutual information and 0 < lambda2\textasciicircum 2/max(d1,d2) <= 1. For every random variable W on that space the sum I(X;Y|W) + I(W;X|Y) + I(W;Y|X) is at least -3 log(exp(-I(X;Y)/3) + (lambda2/lambda1)\textasciicircum(2/3)), and at least min(I(X;Y), 2 log(lambda1/lambda2)) - 3 log 2 if lambda2 > 0. Finally, the incidence graphs between the points of the affine plane over the field with 2\textasciicircum r elements, r >= 2, and the labelled binary hyperplanes of its lines are right-heavy expanders, and for every uniform edge, with W the line of Y, the shape value at (2/5,1/5) exceeds the minimal shape by (1/20 + o(1)) H(X,Y) as r tends to infinity. These results answer two questions of Matveev and Romashchenko and show that their conjecture on the shape function of pairs on expanders fails for right-heavy expanders. The results are formalised in Lean 4},
  pdfkeywords={Ingleton inequality, mutual information, conditional independence, biregular graphs, singular values, expanders, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $(X,Y)$ be a uniformly random edge of a finite biregular bipartite graph with degrees
$d_1,d_2$, and let $\lambda_1\ge\lambda_2$ be the two largest singular values of its biadjacency
matrix, counted with multiplicity and padded with zeros. We prove that for all random variables
$A,B$ on the same finite probability space the Ingleton deficit
$I(X;Y)-I(X;Y\mid A)-I(X;Y\mid B)-I(A;B)$ is at most $\log\max\{1,\lambda_2^2/\lambda_1\}+\frac{144}5$
nats, without a lower bound on $I(X;Y)$. Replacing $\lambda_1$ by $\max(d_1,d_2)$ fails even after
adding $C\log H(X,Y,A,B)+D$, for arbitrary fixed reals $C,D$, on examples with arbitrarily large
mutual information and $0<\lambda_2^2/\max(d_1,d_2)\le1$. For every random variable $W$ on that
space the sum $I(X;Y\mid W)+I(W;X\mid Y)+I(W;Y\mid X)$ is at least
$-3\log(e^{-I(X;Y)/3}+(\lambda_2/\lambda_1)^{2/3})$, and at least
$\min\{I(X;Y),2\log(\lambda_1/\lambda_2)\}-3\log2$ if $\lambda_2>0$. Finally, the incidence
graphs between the points of the affine plane over the field with $2^r$ elements, $r\ge2$, and the
labelled binary hyperplanes of its lines are right-heavy expanders, and for every uniform edge, with $W$ the line of $Y$, the shape value at $(\frac25,\frac15)$ exceeds the
minimal shape by $(\frac1{20}+o(1))H(X,Y)$ as $r\to\infty$. These results answer two questions of
Matveev and Romashchenko and show that their conjecture on the shape function of pairs on expanders
fails for right-heavy expanders. The results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\input{sections/intro}

\section{Uniform edges and the centred matrix}\label{sec:defs}

\input{sections/defs}

\section{A constant loss in the spectral Ingleton inequality}\label{sec:tail}

\input{sections/tail}

\section{Why the larger degree fails}\label{sec:flats}

\input{sections/flats}

\section{Entanglement and the shape at one third}\label{sec:third}

\input{sections/third}

\section{A shape gap on right-heavy expanders}\label{sec:lines}

\input{sections/lines}

\section{Open questions}\label{sec:open}

What is the least real number $c$ such that
$I(X;Y)-I(X;Y\mid A)-I(X;Y\mid B)-I(A;B)\le\log\max\{1,\lambda_2^2/\lambda_1\}+c$ for every finite
biregular relation, every uniform edge $(X,Y)$ of it on a finite probability space and all random
variables $A,B$ on that space? What is the least real number $c'$ for which
\cref{thm:entanglement} holds with $3\log2$ replaced by $c'$?

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to a numbered statement, or to the unnumbered
paragraphs of definitions and facts of the section it names, including definitions and auxiliary
declarations where the printed statement combines several facts, and the files that contain them.
For \cref{thm:ingleton,thm:larger-degree,thm:entanglement,thm:shape-gap} they are declarations of
batch \texttt{B0165} of \cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}} and of the Lake
project \texttt{papers/P0054/lean} of \cite{li2026math}; for
\cref{def:extension,prop:spectrum,prop:tail,cor:ingleton,cor:extrema} they are declarations of that Lake
project, together with the declarations of batch \texttt{B0165} named in the same row; for all
other rows they are declarations of batch \texttt{B0165}.

A path such as \texttt{B0165/Statements/Main.lean} denotes the file
\path{batches/B0165/B0165/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the
tag \texttt{B0165}, and the names in it are relative to the namespace \texttt{B0165}. The file
\texttt{B0165/Information/Basic.lean} is a copy of the file
\path{batches/B0154/B0154/Info/Basic.lean} of the same repository with the namespace and the import
of the statement file changed, and the definitions \path{IsLaw}, \path{law}, \path{entropy},
\path{condEntropy}, \path{mutualInfo}, \path{condMutualInfo} and \path{ingletonDeficit} of
\texttt{B0165/Statements/Main.lean} are those of \path{batches/B0154/B0154/Statements/Main.lean}.
A path such as \texttt{P0054/Theorems.lean} denotes the file
\path{papers/P0054/lean/P0054/Theorems.lean} of \cite{li2026math}, and the names in it are
relative to the namespace \texttt{P0054}. The batch and the Lake project use Lean~4 and the
Mathlib commit \texttt{fc4f59e5} recorded in \path{papers/P0054/lean/lake-manifest.json}.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{sec:laws}] \path{IsLaw}, \path{law}, \path{entropy}, \path{condEntropy}, \path{mutualInfo}, \path{condMutualInfo}, \path{ingletonDeficit}, \path{shapeValue}, \path{minimalShape}, in \path{B0165/Statements/Main.lean}
\item[\cref{sec:facts}] \path{supportImage}, \path{sum_mul_comp}, \path{entropy_eq}, \path{entropy_congr}, \path{condEntropy_nonneg}, \path{entropy_le_log_card}, \path{mutualInfo_nonneg}, \path{condMutualInfo_nonneg}, \path{condMutualInfo_eq_zero_of_factor}, \path{mutualInfo_eq_chain}, \path{mutualInfo_comp_comp_le}, \path{edgeCount_of_isBiregular}, \path{edgeCount_of_isBiregular'}, \path{exists_isUniformEdge}, \path{IsUniformEdge.law_comp}, \path{IsUniformEdge.edge}, \path{IsUniformEdge.edgeCount_pos}, \path{IsUniformEdge.entropy_pair}, \path{IsUniformEdge.entropy_fst}, \path{IsUniformEdge.entropy_snd}, \path{IsUniformEdge.pos_facts}, \path{IsUniformEdge.law_fst}, \path{IsUniformEdge.law_snd}, in \path{B0165/Information/Basic.lean}, \path{B0165/Information/Independence.lean}, \path{B0165/Information/Uniform.lean}, \path{B0165/Ingleton/Deficit.lean}, \path{B0165/Spectral/Mixing.lean}
\end{itemize}
\end{small}
\input{leanmap}

\end{document}

%% file: sections/intro.tex

Let $(X,Y)$ be a uniformly random edge of a finite biregular bipartite graph with degrees
$d_1,d_2$, and let $\lambda_1\ge\lambda_2$ be the two largest singular values of its biadjacency
matrix (\cref{def:edge,def:spectral}). We ask how far $\lambda_2$ governs how much of the
dependence between $X$ and $Y$ further random variables can explain. Zhang \cite[\S4.1, p.~54]{Zhang2003} measures a third variable $W$ by
$I(X;Y\mid W)+I(W;Y\mid X)+I(W;X\mid Y)$, our $T_W$, and takes its infimum over $W$, and
\cite[\S4.2, pp.~57--58]{Zhang2003} measures two variables $A,B$ by
$I(X;Y\mid A)+I(X;Y\mid B)+I(A;B)$, which is $I(X;Y)-\Delta(X,Y;A,B)$ for the Ingleton deficit
$\Delta$ of \cref{sec:laws}, and takes its infimum over $A,B$. Matveev and Romashchenko write $\Ent$
for the infimum of $T_W$ \cite[(7.1.A), p.~34]{MatveevRomashchenkoProfiles} and $S(\alpha,\beta)$
for the supremum of the \emph{shape value}
$s_W(\alpha,\beta)=\alpha H(X\mid W)+\beta H(Y\mid W)-I(X;Y\mid W)$
\cite[\S3.3, pp.~15--16]{MatveevRomashchenkoProfiles}; here $W$ ranges over extensions, which may
enlarge the finite probability space (\cref{def:extension}). A constant $W$, $W=Y$ and $W=X$ give
$\alpha H(X)+\beta H(Y)-I(X;Y)$, $\alpha H(X\mid Y)$ and $\beta H(Y\mid X)$, whose maximum is the
minimal shape $\smin(\alpha,\beta)$, so that $\smin\le S$ for $\alpha,\beta\ge0$
(\cref{def:extension}; \cite[\S3.5, p.~19]{MatveevRomashchenkoProfiles} states this for
$\alpha,\beta\in[0,1]$).

\paragraph{Two variables.} \Cref{thm:ingleton} proves
$\Delta\le\log\max\{1,\lambda_2^2/\lambda_1\}+\frac{144}5$, where $\frac{144}5\le64$, for every
uniform edge of every finite biregular graph and all maps $A,B$ on the same finite probability
space, with no lower bound on $I(X;Y)$ and no regularity of $A$ or $B$. Since $\Delta\le I(X;Y)$
always, by the opening assertion of \cref{cor:ingleton}, the bound has content only when
$I(X;Y)>\log\max\{1,\lambda_2^2/\lambda_1\}+\frac{144}5$.

Since $\lambda_1=\sqrt{d_1d_2}\le\max(d_1,d_2)$ (\cref{prop:spectrum}(a)), replacing $\lambda_1$ by
$\max(d_1,d_2)$ would strengthen \cref{thm:ingleton}; \cref{thm:larger-degree}(c) shows that this
fails even with an added loss in the joint entropy: for every $\varepsilon>0$ and all $C,D\in\R$
some uniform edge and maps $A,B$ have $I(X;Y)\ge\varepsilon$, $I(X;Y\mid A)=I(X;Y\mid B)=0$,
$0<\lambda_2^2/\max(d_1,d_2)\le1$ and
$\Delta>\log\max\{1,\lambda_2^2/\max(d_1,d_2)\}+C\log H(X,Y,A,B)+D$.

\paragraph{Comparison for the Ingleton deficit.} Write $H_4=H(X,Y,A,B)$; $\Delta$ is the negative
of the expression $\mathrm{ing}(X,Y,A,B)$ of \cite[p.~5]{MatveevRomashchenkoSpectral}. For fixed
$\varepsilon_0>0$, Theorems~A and~5.A of \cite[pp.~3 and~15]{MatveevRomashchenkoSpectral} give
$\Delta\le\log(\lambda_2^2/\lambda_1)+O(\log H_4)$ for all $A,B$ when $I(X;Y)>\varepsilon_0$ and
when $I(X;Y)\ge\varepsilon_0$ (condition $(*)$) respectively, and Proposition~3.1.B gives a loss
$O(1)$ under $(*)$ when every subtuple of $(X,Y,A,B)$ is uniform on its support
\cite[pp.~5--6 and~9]{MatveevRomashchenkoSpectral}. \Cref{thm:ingleton} removes the information
threshold and the entropy-dependent loss for arbitrary extensions, while it retains the uniformity
of the underlying edge. If the graph has $m$ left and $n$ right vertices, $N$ edges and $\min\{m,n\}>1$, then
$\lambda_2^2\ge(N-d_1d_2)/(\min\{m,n\}-1)$; if $I(X;Y)>0$, then $(1-e^{-I(X;Y)})\max(d_1,d_2)\le\lambda_2^2$, so
$\lambda_2>0$ and the $\lambda_i$ are the eigenvalues used in
\cite[\S2.3, p.~7]{MatveevRomashchenkoSpectral} (\cref{sec:spectrum}). For connected biregular
graphs, Corollaries~3 and~4 of \cite[p.~264]{HoholdtJanwa2012} state
$\eta_2^2\ge(N-d_1d_2)/(r-1)$ and $\eta_2^2\ge(N-d_1d_2)/(m-1)$ for the second largest adjacency
eigenvalue $\eta_2$, $r$ the rank of the biadjacency matrix, and Proposition~2.3.C and
Corollary~2.4.A of \cite[p.~8]{MatveevRomashchenkoSpectral} state, for every $\varepsilon>0$ and
some $C(\varepsilon)$, $2\log\lambda_2\ge\log\max(d_1,d_2)-C$ when $N\le e^{-\varepsilon}mn$, and
$2\log\lambda_2\ge\frac12(H(X\mid Y)+H(Y\mid X))-C$ for pairs uniform on the edges with
$I(X;Y)\ge\varepsilon$. By \cref{cor:ingleton}, moreover, if $I(X;Y)>0$, then
\[
\Delta\le\min\bigl\{I(X;Y),\ \log(\lambda_2^2/\lambda_1)-\log(1-e^{-I(X;Y)})+\tfrac{144}5\bigr\}.
\]
Open Problem~E \cite[\S7.1.3, p.~21]{MatveevRomashchenkoSpectral} asks either for the optimal
$C_1,C_2,C_3>0$ in
$\Delta\le\min\{I(X;Y),\log(\lambda_2^2/\lambda_1)+C_1\log H_4-C_2\log(1-e^{-I(X;Y)})+C_3\}$, read
as $\Delta\le0$ at $I(X;Y)=0$, for every uniform edge of a biregular graph and all $A,B$, or for an
alternative bound of a possibly tighter form. The display above has this form without the term in
$H_4$. At $I(X;Y)\ge\varepsilon>0$ its unclipped logarithm carries the loss
$\frac{144}5-\log(1-e^{-\varepsilon})$, which answers Question~7.1.B of
\cite[\S7.1.2, p.~21]{MatveevRomashchenkoSpectral}, whether $O(\log H_4)$ in Theorem~A can be
replaced by $O(\log H(X,Y))$ or $O(1)$, in the second form. Question~7.1.A
\cite[\S7.1.1, p.~20]{MatveevRomashchenkoSpectral} asks whether Theorem~5.A can be strengthened to
$\mathrm{ing}\ge-2\log\lambda_2+\max\{H(X\mid Y),H(Y\mid X)\}-O(\log H_4)$. As
$H(Y\mid X)=\log d_1$ and $H(X\mid Y)=\log d_2$ (\cref{cor:ingleton}), this reads
$\Delta\le\log(\lambda_2^2/\max(d_1,d_2))+O(\log H_4)$, and \cref{thm:larger-degree}(c) answers it
in the negative at every positive threshold on $I(X;Y)$.

\paragraph{One variable.} \Cref{thm:entanglement} proves, for every uniform edge of every finite
biregular graph and every $W$ on the same finite probability space, with $I=I(X;Y)$,
\[
T_W\ge-3\log\bigl(e^{-I/3}+(\lambda_2/\lambda_1)^{2/3}\bigr),
\]
and, if $\lambda_2>0$, $T_W\ge\min\{I,2\log(\lambda_1/\lambda_2)\}-3\log2$; no lower bound on $I$
is assumed. Both bounds pass to $\Ent$, which equals $2\log\lambda_1-3S(\frac13,\frac13)$, and
$\Ent=I=0$ when $\lambda_2=0$ (\cref{cor:extrema}(i), (ii)). Conjecture~B of
\cite[p.~3]{MatveevRomashchenkoSpectral} asserts that a universal $C>0$ gives
$T_W\ge\min\{I,2\log(\lambda_1/\lambda_2)\}-C\log H(X,Y)$ for every pair uniform on its support and
every $W$, and through the identity $\Ent=2S(\frac12,\frac12)-3S(\frac13,\frac13)$ of
Proposition~7.1.B \cite[p.~34]{MatveevRomashchenkoProfiles}, Theorem~7.1.C
\cite[p.~35]{MatveevRomashchenkoProfiles} proves
$\Ent\ge\min\{I,2\log(\lambda_1/\lambda_2)\}-O(\log H(X,Y))$ on graphs with at least three edges and
$I(X;Y)>\log2$, which they call \emph{admissible}
\cite[\S\S4.1--4.2, pp.~24--25]{MatveevRomashchenkoProfiles}. For $\lambda_2>0$,
\cref{thm:entanglement} gives a constant-error version for each $W$ on every finite biregular graph.
For $N\ge3$ and $I>0$ it also gives the logarithmic form of Conjecture~B for uniform edges of
biregular graphs: then $\lambda_2>0$, and both $T_W$ and $\Ent$ are at least $\min\{I,2\log(\lambda_1/\lambda_2)\}-\frac{3\log2}{\log\log3}\log H(X,Y)$.
For the relation $x=y$ on $\{0,1\}$, every uniform edge for a law and $W=X$ give $T_W=0$,
$I=H(X,Y)=\log2$ and $\lambda_1=\lambda_2=1$, so that
$T_W<\min\{I,2\log(\lambda_1/\lambda_2)\}-C\log H(X,Y)$ for every $C>0$.

\paragraph{A shape gap.} Let $K$ be a finite field of characteristic two with $Q\ge4$ elements and
$q=Q$ as a real number, and join a point of $K^2$ to a triple of an affine line $\ell$, a nonzero
additive form $\varphi\colon K\to\Zm2$ and a bit $c$ when the point is $P_\ell(t)$ with
$\varphi(t)=c$; this is the line-incidence graph of \cref{def:lines}. It is biregular of degrees
$d_1=Q^2-1$ and $d_2=Q/2$, with $\lambda_2^2=q^2-q/2\le d_1$. Revealing the line, $W=\pi_1Y$, leaves
$H(X\mid W)=\log q$ and $H(Y\mid W)=\log(2(q-1))$, and $I(X;Y\mid W)=\log2$; by the definition of
the relation, the point, the line and the form determine the bit $c=\varphi(t)$.
\Cref{thm:shape-gap} gives
\[
s_W(\tfrac25,\tfrac15)-\smin(\tfrac25,\tfrac15)=\tfrac15\log\frac{q^2}{16(q+1)},
\]
and wherever $\gamma=\min\{1-\alpha-2\beta,\beta,\alpha-\beta\}>0$ the difference is at least
$\gamma\log q-\log2$ (\cref{thm:shape-gap}(3)); so for all $C,D\in\R$ some field and uniform edge give
$s_W(\alpha,\beta)$, and hence $S(\alpha,\beta)$, larger than $\smin(\alpha,\beta)+C\log H(X,Y)+D$.
Divided by $H(X,Y)$ the gap at $(\frac25,\frac15)$ tends to $\frac1{20}$ along $q=2^r$
(\cref{sec:lines-region}), so for every $\varepsilon>0$, every field with $2^r$ elements, $r$ large
enough, and every uniform edge satisfy
$(S(\frac25,\frac15)-\smin(\frac25,\frac15))/H(X,Y)>\frac1{20}-\varepsilon$.

\paragraph{Comparison for the shape.} Matveev and Romashchenko call a family of graphs a
\emph{right-heavy expander family} if some $C\ge0$ gives $2\log\lambda_2\le\log d_1+C$ for all its
members, and balanced if this holds also with $d_2$ in place of $d_1$, with $\lambda_2$ the second
largest eigenvalue of the graph \cite[\S\S4.1--4.2, pp.~24--25]{MatveevRomashchenkoProfiles}. In the
paragraph before Corollary~7.2.E they conjecture that for pairs supported on expanders $S$ equals
$\smin$ on the whole square $[0,1]^2$ up to an error logarithmic in $H(X,Y)$, and Corollary~7.2.E
proves $S\le\smin+O(\log H(X,Y))$ on balanced expanders \cite[p.~38]{MatveevRomashchenkoProfiles},
while Theorem~7.2.D bounds $S$ on right-heavy expanders by the maximum of
$\alpha H(X)+\beta H(Y)-I(X;Y)$, $\beta H(Y\mid X)$ and
$\alpha H(X\mid Y)+\beta(H(Y\mid X)-H(X\mid Y))$, up to $O(\log H(X,Y))$
\cite[p.~37]{MatveevRomashchenkoProfiles}. The line-incidence graphs have at least three edges,
$I(X;Y)>\log2$ and $0<\lambda_2^2\le d_1$ (\cref{sec:lines-region}), and their singular values
$\lambda_1,\lambda_2$ are the two largest eigenvalues of the graph (\cref{sec:spectrum}). They are
therefore admissible and right-heavy with constant $C=0$, and on them the gap above exceeds every
allowance $C\log H(X,Y)+D$. The conjecture of p.~38 thus fails for right-heavy expanders.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib, in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0165}{\texttt{B0165}} of
\cite{clarelab2026math}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0054/lean}{\texttt{papers/P0054/lean}} of
\cite{li2026math}; \cref{app:lean} lists the declarations.

%% file: sections/defs.tex
\subsection{Laws and information quantities}\label{sec:laws}

Logarithms are natural. In the definitions, division and logarithm are the total operations on $\R$ with $a/0=0$,
$\log0=0$ and $\log x=\log\abs x$ for $x<0$. Tuples associate to the right:
$(f,g,h)$ is $\omega\mapsto(f(\omega),(g(\omega),h(\omega)))$. Sets of values of random variables
are arbitrary; only the sample space is finite. Let $\Omega$ be a finite set and
$\mu\colon\Omega\to\R$. Then $\mu$ is a \emph{law} if $\mu_\omega\ge0$ for every $\omega$ and
$\sum_\omega\mu_\omega=1$. For $f\colon\Omega\to S$ the \emph{law of $f$} is
$p_f(s)=\sum_{\omega:\,f(\omega)=s}\mu_\omega$; we write $p(x,y)$ for $p_{(X,Y)}(x,y)$, and
similarly for other tuples. For maps $f,g,h$ on $\Omega$ the \emph{entropy}, \emph{conditional
entropy}, \emph{mutual information} and \emph{conditional mutual information} are
\[
\begin{aligned}
H(f)&=\sum_{s\in f(\Omega)}-p_f(s)\log p_f(s),&
H(f\mid g)&=H(f,g)-H(g),\\
I(f;g)&=H(f)+H(g)-H(f,g),&
I(f;g\mid h)&=H(f,h)+H(g,h)-H(h)-H(f,g,h).
\end{aligned}
\]
For maps $X,Y,A,B,W$ on $\Omega$ and $\alpha,\beta\in\R$, the \emph{Ingleton deficit}, the
\emph{shape value} of $W$, the \emph{minimal shape} and the sum $T_W$ are
\[
\begin{aligned}
\Delta(X,Y;A,B)&=I(X;Y)-I(X;Y\mid A)-I(X;Y\mid B)-I(A;B),\\
s_W(\alpha,\beta)&=\alpha H(X\mid W)+\beta H(Y\mid W)-I(X;Y\mid W),\\
\smin(\alpha,\beta)&=\max\{\alpha H(X)+\beta H(Y)-I(X;Y),\ \alpha H(X\mid Y),\ \beta H(Y\mid X)\},\\
T_W&=I(X;Y\mid W)+I(W;X\mid Y)+I(W;Y\mid X).
\end{aligned}
\]

\subsection{Uniform edges and singular values}\label{sec:edges}

\begin{definition}\label{def:edge}
Let $L,R$ be finite sets, $E\subseteq L\times R$ a relation, written $E(x,y)$, and
$d_1,d_2\in\N$. The relation is \emph{biregular of degrees $d_1,d_2$} if every $x\in L$ has exactly
$d_1$ elements $y$ with $E(x,y)$ and every $y\in R$ has exactly $d_2$ elements $x$ with $E(x,y)$.
Its number of edges is $N=\card{\{(x,y)\in L\times R:E(x,y)\}}$. For a finite $\Omega$,
$\mu\colon\Omega\to\R$, $X\colon\Omega\to L$ and $Y\colon\Omega\to R$, the pair $(X,Y)$ is a
\emph{uniform edge} of $E$ if for all $x\in L$ and $y\in R$
\[
p(x,y)=\begin{cases}1/N,& E(x,y),\\ 0,&\text{otherwise.}\end{cases}
\]
\end{definition}

Being a uniform edge concerns the pair law only and is separate from $\mu$ being a law; maps
$A,B,W$ on the same $\Omega$ may carry randomness beyond $(X,Y)$. We write
$m=\card L$, $n=\card R$, $\sigma=\sqrt{d_1d_2}$ and $\rho=d_2/m$.

\begin{definition}\label{def:spectral}
For a relation $E$ on finite $L,R$ the \emph{biadjacency matrix} $M\in\R^{L\times R}$ has
$M_{xy}=1$ if $E(x,y)$ and $M_{xy}=0$ otherwise, and for $d_2\in\N$ the \emph{centred matrix} is
$U_{xy}=M_{xy}-d_2/m$. Let $T\colon\R^L\to\R^R$, $(Tf)_y=\sum_xM_{xy}f_x$, be the linear map of
$M\tr$ between the Euclidean spaces $\R^L$ and $\R^R$, and let
$\theta_0\ge\theta_1\ge\dots\ge\theta_{m-1}$ be the eigenvalues, counted with multiplicity, of the
self-adjoint map $T^*T$ of $\R^L$, whose matrix is $MM\tr$. The \emph{singular values} of $E$ are
$\lambda_{i+1}=\sqrt{\theta_i}$ for $i<m$ and $\lambda_{i+1}=0$ for $i\ge m$: the list is padded
with zeros, and $\lambda_1,\lambda_2$ belong to the indices $0,1$ of the eigenvalue list.
\end{definition}

\begin{definition}\label{def:extension}
Let $E$ be a relation on finite $L,R$. An \emph{extension} of $E$ consists of a finite set
$\Omega'$, a law $\mu'$ on $\Omega'$, a uniform edge $(X',Y')$ of $E$ for $\mu'$ and a map $W'$
from $\Omega'$ to a set. For $\alpha,\beta\in\R$ let $\mathcal S(\alpha,\beta)$ and $\mathcal T$ be
the sets of the values $s_{W'}(\alpha,\beta)$ and $T_{W'}$ of all extensions, computed with
$\mu',X',Y'$, and let $S(\alpha,\beta)=\sup\mathcal S(\alpha,\beta)$ and $\Ent=\inf\mathcal T$, where the supremum of a set that is empty or not bounded above, and the infimum of a set that is empty or not bounded below, are taken to be $0$.
\end{definition}

Here $\Omega'$ ranges over all finite sets, so $W'$ may use randomness that a given sample space
does not carry. If $\mu$ is a law on $\Omega$, $X,Y$ are maps on
$\Omega$ and $W$ is the map from $\Omega$ to a one-point set, then
$s_W(\alpha,\beta)=\alpha H(X)+\beta H(Y)-I(X;Y)$ for all $\alpha,\beta\in\R$ and $T_W=I(X;Y)$. If
moreover $E$ is biregular, $(X,Y)$ is a uniform edge of $E$ and $\alpha,\beta\ge0$, then
$\mathcal S(\alpha,\beta)$ is nonempty and bounded above, $\mathcal T$ is nonempty and bounded below,
and $\smin(\alpha,\beta)\le S(\alpha,\beta)$. Indeed, $(X,W)$, $(Y,W)$, $(X,Y,W)$ have the fibres
of $X$, $Y$, $(X,Y)$ and $H(W)=0$; likewise $W=Y$ and $W=X$ give $s_W=\alpha H(X\mid Y)$ and
$s_W=\beta H(Y\mid X)$, so the three terms of $\smin$ lie in $\mathcal S(\alpha,\beta)$; and by
\cref{sec:facts}, $s_{W'}(\alpha,\beta)\le\alpha H(X')+\beta H(Y')=\alpha\log m+\beta\log n$ and
$T_{W'}\ge0$ for every extension.

\subsection{Standard facts}\label{sec:facts}

For finite $\Omega$, $\mu\colon\Omega\to\R$ and $f\colon\Omega\to S$ the \emph{positive image}
is $D_f=\{f(\omega):\mu_\omega>0\}$, and for $F\colon\Omega\to\R$ we write
$\E F=\sum_\omega\mu_\omega F(\omega)$. Let $\mu\ge0$. Averages may be taken over the positive
image: $\sum_\omega\mu_\omega\varphi(f(\omega))=\sum_{s\in D_f}p_f(s)\varphi(s)$ for
$\varphi\colon S\to\R$, and $H(f)=\E\bigl(-\log p_f(f)\bigr)$. If $f(\omega)=f(\omega')$ exactly when
$g(\omega)=g(\omega')$, for all $\omega,\omega'$ of positive mass, then $H(f)=H(g)$. Always
$H(f\mid g)\ge0$. If $\mu$ is a
law, then $H(f)\le\log\card{D_f}$, $I(f;g)\ge0$ and $I(f;g\mid h)\ge0$ for all maps $f,g,h$ on
$\Omega$; if $S_1,S_2$ are finite, $X\colon\Omega\to S_1$, $Y\colon\Omega\to S_2$, $A\colon\Omega\to S_3$, and there are $F\colon S_1\times S_3\to\R$ and $G\colon S_2\times S_3\to\R$ with $p(x,y,a)=F(x,a)G(y,a)$ for all $x,y,a$, then
$I(X;Y\mid A)=0$; and for $A\colon\Omega\to S_1$, $B\colon\Omega\to S_2$ and maps
$\varphi\colon S_1\to W_1$, $\psi\colon S_2\to W_2$,
\[
I(A;B)=I(\varphi A;\psi B)+I(A;\psi B\mid\varphi A)+I(A;B\mid\psi B)\ge I(\varphi A;\psi B).
\]

Let $E$ be a relation on finite $L,R$. If $E$ is biregular of degrees $d_1,d_2$, then
$N=md_1=nd_2$. If $N>0$, some law on a finite set has a uniform edge of $E$. Let $(X,Y)$ be a
uniform edge of $E$ for $\mu$ on a finite $\Omega$. For every $F\colon L\times R\to V$ and $v\in V$,
\[
p_{F(X,Y)}(v)=\card{\{(x,y):E(x,y),\ F(x,y)=v\}}/N .
\]
If $\mu\ge0$, then $E(X(\omega),Y(\omega))$ whenever $\mu_\omega>0$. If $\mu$ is a law, then
$N>0$ and $H(X,Y)=\log N$; if in addition $E$ is biregular of degrees $d_1,d_2$, then
$m,n,d_1,d_2>0$, $p_X(x)=1/m$ and $p_Y(y)=1/n$ for all $x\in L$, $y\in R$, $H(X)=\log m$ and
$H(Y)=\log n$.

\subsection{The spectrum of a biregular relation}\label{sec:spectrum}

\begin{proposition}\label{prop:spectrum}
Let $E$ be a relation on finite $L,R$, biregular of degrees $d_1,d_2$.
\begin{enumerate}[label=(\alph*)]
\item If $L\ne\emptyset$, then $\lambda_1^2=d_1d_2$.
\item If $d_2>0$, $m>1$ and $c\in\N$ is such that any two distinct $x,x'\in L$ have exactly $c$
common neighbours $y$, then $\lambda_2^2=d_1-c$.
\item For all $a\colon L\to\C$ and $b\colon R\to\C$,
\[
\Bigl\lvert\sum_{x\in L}\sum_{y\in R}U_{xy}a_xb_y\Bigr\rvert
\le\lambda_2\Bigl(\sum_x\abs{a_x}^2\Bigr)^{1/2}\Bigl(\sum_y\abs{b_y}^2\Bigr)^{1/2},
\]
and in particular the same holds for all $a\colon L\to\R$ and $b\colon R\to\R$.
\item Let $\mu$ be a law, $(X,Y)$ a uniform edge of $E$ and $\ell\in\R$ with
$\abs{\sum_{x,y}U_{xy}f_xg_y}\le\ell\nrm f\nrm g$ for all $f\colon L\to\R$, $g\colon R\to\R$. Then
for all $a\colon L\to\R$ and $b\colon R\to\R$
\[
\E\,a(X)b(Y)\le\E\,a(X)\,\E\,b(Y)+\frac{\ell}{\sigma}\sqrt{\E\,a(X)^2}\sqrt{\E\,b(Y)^2}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Let $T$ be as in \cref{def:spectral}. Cauchy--Schwarz in each column gives
$\nrm{Tf}^2\le d_1d_2\nrm f^2$, and $T^*T\one=d_1d_2\one$; testing the bound on an orthonormal
eigenbasis gives (a). If $f\perp\one$ and $m>1$, then $\nrm{Tf}^2\le\theta_1\nrm f^2$: in case of a
tie $\theta_1=\theta_0$ this is the norm bound, and otherwise the top eigenspace is the line of
$\one$. In (b), $(T^*Tw)_x=d_1w_x+c\sum_{x'\ne x}w_{x'}=(d_1-c)w_x$ for $w\perp\one$. The spectral
multiset of $T^*T$ therefore consists of one entry $d_1d_2$ from the constant subspace and $m-1$
entries $d_1-c$ from its orthogonal complement; these entries may coincide, and $d_1-c\le d_1d_2$.
For (c), biregularity gives $\sum_xU_{xy}u_x=(Tw)_y$ with $w=u-\bar u\one$, $\bar u=\sum_xu_x/m$, and
subtracting the mean lowers $\nrm u^2$ by $m\bar u^2$; for $m\le1$ both sides are trivial. Apply
this to the real and imaginary parts of $a$, add, and use Cauchy--Schwarz against $b$. For (d),
$m,n,d_1,d_2>0$ and $\E\,a(X)b(Y)=\frac1N\sum_{x,y}(U_{xy}+d_2/m)a_xb_y$ by \cref{sec:facts}. As
$\sum_xa_x=m\,\E\,a(X)$, $\sum_yb_y=n\,\E\,b(Y)$ and $N=nd_2$, the constant part is
$\E\,a(X)\,\E\,b(Y)$; as $\nrm a^2=m\,\E\,a(X)^2$, $\nrm b^2=n\,\E\,b(Y)^2$ and $N=\sqrt{mn}\,\sigma$,
the centred part is at most $\frac\ell N\nrm a\nrm b=\frac\ell\sigma\sqrt{\E\,a(X)^2}\sqrt{\E\,b(Y)^2}$.
\end{proof}

Let $\eta_1\ge\eta_2\ge\dots$ be the eigenvalues, with multiplicity, of the symmetric matrix $A_E$
on $L\sqcup R$ with $A_E(x,y)=A_E(y,x)=M_{xy}$ for $x\in L$, $y\in R$ and all other entries zero.
If $\lambda_2>0$, then $\eta_1=\lambda_1$ and $\eta_2=\lambda_2$. For the relation
on $\{*\}\times\{*\}$ that relates $*$ to $*$, $\lambda_1=1$ and $\lambda_2=0$, while
$A_E=\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$ has $\eta_1=1$ and $\eta_2=-1$.

%% file: sections/tail.tex
This section proves the following theorem.

\begin{theorem}\label{thm:ingleton}
Let $L,R$ be finite sets, $E$ a relation on $L\times R$, biregular of degrees $d_1,d_2\in\N$, let
$\Omega$ be a finite set and $S,T$ sets, and let $\mu\colon\Omega\to\R$, $X\colon\Omega\to L$,
$Y\colon\Omega\to R$, $A\colon\Omega\to S$ and $B\colon\Omega\to T$. If $\mu$ is a law and $(X,Y)$ is
a uniform edge of $E$, then
\[
\Delta(X,Y;A,B)\le\log\max\{1,\lambda_2^2/\lambda_1\}+\tfrac{144}5,
\]
and $\frac{144}5\le64$; in particular $\Delta(X,Y;A,B)\le\log\max\{1,\lambda_2^2/\lambda_1\}+64$.
\end{theorem}

If $E$ has no edges, no law has a uniform edge of $E$ (\cref{sec:facts}), and the theorem is
vacuous.

\subsection{Densities, two identities and a branch}\label{sec:tail-densities}

Throughout \cref{sec:tail-densities,sec:tail-level,sec:tail-sum}, except in \cref{lem:cuts,lem:kernel} and the paragraph before \cref{lem:kernel}, which state their own hypotheses, $E$ is biregular of degrees
$d_1,d_2$ on finite $L,R$, $\mu$ is a law on a finite $\Omega$, $(X,Y)$ is a uniform edge of $E$,
$A\colon\Omega\to S$ and $B\colon\Omega\to T$ with $S,T$ finite, and $\ell>0$ is a real number with
$\abs{\sum_{x,y}U_{xy}f_xg_y}\le\ell\nrm f\nrm g$ for all $f\colon L\to\R$, $g\colon R\to\R$. For an
event $P$ write $\Pr(P)=\sum_{\omega:P(\omega)}\mu_\omega$. Put
\[
\Rst=\log\sigma-\log\ell,\qquad g=2\log\ell-\log\sigma,\qquad G=\max\{0,g\}.
\]

For maps $f,f',h$ on $\Omega$ and values $s,t,w$ the \emph{pair density} and the \emph{conditional
density} are
\begin{gather*}
i(f;f')(s,t)=\log p(s,t)-\log p(s)-\log p(t),\\
i(f;f'\mid h)(s,t,w)=\log p(s,t,w)+\log p(w)-\log p(s,w)-\log p(t,w),
\end{gather*}
with $p$ the law of the tuple of maps indicated by the arguments; at $\omega$ they are evaluated at
the values of the maps. By \cref{sec:facts}, $\E\,i(f;f')=I(f;f')$ and $\E\,i(f;f'\mid h)=I(f;f'\mid h)$.
For the pair density, cancellation against the positive joint probabilities leaves the sum of
$p(s)p(t)$ over their joint support, and for the conditional density the corresponding sum is
bounded by the sum over $w$; so, with $e^{-i}$ taken at atoms of positive mass,
\[
\E\,e^{-i(f;f')}\le\sum_{s,t}p(s)p(t)\le1,\qquad
\E\,e^{-i(f;f'\mid h)}\le\sum_{w:\,p(w)>0}\frac{\sum_sp(s,w)\sum_tp(t,w)}{p(w)}\le1 .
\]
Markov's inequality gives, for every real $u$,
$\Pr(i(f;f')<-u)\le e^{-u}$ and $\Pr(i(f;f'\mid h)<-u)\le e^{-u}$.

Values of $X,Y,A,B$ are written $x,y,\alpha,\beta$, at an atom $\omega$ those of the maps at $\omega$,
and $Z$ stands for $X$ or $Y$, with values $z$. Write $a_Z=i(A;Z)(\alpha,z)$, $b_Z=i(B;Z)(\beta,z)$, $j=i(A;B)(\alpha,\beta)$ and
$v=(a_X+a_Y)/2$. The \emph{excess}
\[
e_Z(\alpha,\beta,z)=\log p(z)+\log p(\alpha,\beta)-\log p(\alpha,z)-\log p(\beta,z)
=-\log p(z)+j-a_Z-b_Z
\]
satisfies $e_Z\ge i(A;B\mid Z)$ wherever $p(\alpha,\beta,z)>0$, since $p(\alpha,\beta,z)\le p(\alpha,\beta)$.

The \emph{deficit density} is $D=i(X;Y)-i(X;Y\mid A)-i(X;Y\mid B)-i(A;B)$, so $\E D=\Delta$, and
\[
L_A=\tfrac12\bigl(\log p(x,\alpha)+\log p(y,\alpha)\bigr)-\log p(x,y,\alpha)-\log\ell ,
\]
and $L_B$ likewise with $\beta$. On a positive atom $p(x,y)=1/N$, $p(x)=1/m$, $p(y)=1/n$ and
$N^2=mnd_1d_2$, so $\log p(x,y)=\frac12(\log p(x)+\log p(y))-\log\sigma$. Expanding, the terms
$\log p(\alpha)$ and $\log p(\beta)$ cancel and
\[
\begin{aligned}
-i(X;Y\mid A)-i(X;Y\mid B)-j={}&\log p(x,\alpha)+\log p(y,\alpha)-\log p(x,y,\alpha)\\
&+\log p(x,\beta)+\log p(y,\beta)-\log p(x,y,\beta)-\log p(\alpha,\beta);
\end{aligned}
\]
with the edge identity this gives, on positive atoms,
\[
D=g+L_A+L_B-\tfrac12(e_X+e_Y),\qquad v-j=\Rst-L_A+D+i(X;Y\mid B).
\]

Let $u\ge1$. An atom $\omega$ is in the \emph{$A$-branch} if $\mu_\omega>0$, $D>G+8u$, $L_B\le L_A$, and
each of $j$, $i(X;Y\mid B)$, $i(A;B\mid X)$, $i(A;B\mid Y)$, $a_X$, $a_Y$ is at least $-u$; its
\emph{level} is the natural floor $k=\fl{L_A}_+$. On the $A$-branch,
\[
k\ge3,\quad k\ge\fl{\tfrac72u},\quad k\ge\tfrac52u,\quad L_A\ge k,\quad \abs{e_X},\abs{e_Y}\le4k,\quad v-j\ge\Rst-k+6u .
\]
Indeed $e_Z\ge i(A;B\mid Z)\ge-u$, so the first identity and $g\le G$ give $8u<2L_A+u$; hence
$L_A>\frac72u$, so $k\ge\fl{\frac72u}$ by the monotonicity of the floor, and $k>\frac72u-1$, which gives $k\ge3$ and $k\ge\frac52u$. It also gives
$e_X+e_Y<4(k+1)-16u$, so $e_Z<4k+4-15u\le4k$, while $e_Z\ge-u\ge-4k$. In the second identity use $L_A<k+1$, $D>8u$ and
$i(X;Y\mid B)\ge-u$.

\subsection{The cost of a level}\label{sec:tail-level}

\begin{lemma}\label{lem:cuts}
Let $L,R$ be finite sets, $V\in\R^{L\times R}$ and $\ell'\ge0$ with
$\abs{\sum_{x,y}V_{xy}f_xg_y}\le\ell'\nrm f\nrm g$ for all $f\colon L\to\R$, $g\colon R\to\R$. Let
$h\in\N$, let $C\subset\R$ be finite with $\card C\le2^h$, and let $c\colon L\to\R$,
$d\colon R\to\R$. Then for all $f\colon L\to\R$ and $g\colon R\to\R$
\[
\Bigl\lvert\sum_{(x,y):\,\exists r\in C,\ d_y\le r\le c_x}V_{xy}f_xg_y\Bigr\rvert\le(h+1)\,\ell'\nrm f\nrm g .
\]
\end{lemma}

\begin{proof}
Replacing $f$ by
$f\one_P$ and $g$ by $g\one_Q$ only lowers the norms, so the sum over a rectangle $P\times Q$ costs at
most $\ell'\nrm f\nrm g$. We show by induction on $h\in\N$ that for $\theta\colon L\to\N$ and
$\eta\colon R\to\N$ with values at most $2^h$,
$\abs{\sum_{\eta_y<\theta_x}V_{xy}f_xg_y}\le(h+1)\ell'\nrm f\nrm g$. For $h=0$ the mask is the rectangle
$\{\theta_x=1\}\times\{\eta_y=0\}$. For the step put $H=2^h$, $f^1=f\one_{\{\theta\le H\}}$, $f^2=f-f^1$,
$g^1=g\one_{\{\eta<H\}}$ and $g^2=g-g^1$. The pair $(f^1,g^1)$ carries the ordered mask of
$\min(\theta,H),\min(\eta,H)$, the pair $(f^2,g^2)$ that of $\theta-H,\eta-H$ (truncated subtraction), the pair
$(f^2,g^1)$ the full rectangle, and the pair $(f^1,g^2)$ nothing, since $\eta\ge H\ge\theta$ there. The
induction hypothesis and $ab+cd\le\sqrt{a^2+c^2}\sqrt{b^2+d^2}$ with
$\nrm{f^1}^2+\nrm{f^2}^2=\nrm f^2$ bound the two diagonal blocks together by $(h+1)\ell'\nrm f\nrm g$,
and the rectangle adds $\ell'\nrm f\nrm g$. Finally, the mask of the lemma is $\eta_y<\theta_x$ for
$\theta_x=\card{\{r\in C:r\le c_x\}}$ and $\eta_y=\card{\{r\in C:r<d_y\}}$, both at most $2^h$.
\end{proof}

Put $v(\alpha,x,y)=\frac12\bigl(i(A;X)(\alpha,x)+i(A;Y)(\alpha,y)\bigr)$ and, for $k\in\N$ and real
$u$,
\[
M_k=\sum_{\alpha\in S}\sum_{x\in L}\sum_{y\in R}\frac{p(\alpha,x)p(\alpha,y)}{p(\alpha)}\,
e^{\Rst-v(\alpha,x,y)-k}\,\one_{\{v(\alpha,x,y)\ge\Rst-k+3u\}} .
\]
It collects the contribution of the constant matrix $\rho\one\one\tr$ in the proof of \cref{prop:level}.

For a finite $\Omega$, $\mu\colon\Omega\to\R$ with $\mu_\omega\ge0$ for all $\omega$, maps $A,B,Z$ on $\Omega$ and values $\alpha,\beta,z$ let $a_Z$, $b_Z$, $j$ and $e_Z$ be as in
\cref{sec:tail-densities}, with $Z$ in place of $X$ or $Y$. For real $u$ and $k\in\N$ call
$(\alpha,\beta,z)$ \emph{admissible} if $p(\alpha,\beta,z)>0$, $j\ge-u$ and $\abs{e_Z}\le4k$. Its
\emph{section} is the set of $\beta'$ with $p(\alpha,\beta',z)>0$, $i(A;B)(\alpha,\beta')\ge-u$,
$\fl{e_Z(\alpha,\beta',z)}=\fl{e_Z(\alpha,\beta,z)}$ (integer floors) and
$b_Z(\beta',z)\le b_Z(\beta,z)$, and its \emph{mass} $m_Z$ is the sum of
$p(\alpha,\beta',z)/p(\alpha,z)$ over the section. For a value $z$ of $Z$ let $K_z$ be the measure on
$\R$ that gives mass $p(\beta\mid z)/(8k+1)$, where $p(\beta\mid z)=p(\beta,z)/p(z)$, to the point
\[
\kappa_Z(\beta,\nu)=-\log p(z)-b_Z(\beta,z)-\nu
\]
for every $\beta$ and every integer $\nu\in[-4k,4k]$.

\begin{lemma}\label{lem:kernel}
Let $\Omega$ be finite, $\mu_\omega\ge0$ for all $\omega$, and let $A,B,Z$ be maps on $\Omega$, the
values of $B$ in a finite set. Let $u\ge1$ be real and $k\ge3$ natural. Then every admissible
triple $(\alpha,\beta,z)$ with $m_Z\ge e^{-k}$ satisfies
\[
K_z\bigl([a_Z-j,\,a_Z+2u]\bigr)\ge e^{-15k/2}.
\]
\end{lemma}

\begin{proof}
The kernel does not involve $\alpha$, although the interval does. Put
$\nu=\fl{e_Z(\alpha,\beta,z)}$, an integer in $[-4k,4k]$. For $\beta'$ in the section, the excess formula
gives $\kappa_Z(\beta',\nu)=a_Z-i(A;B)(\alpha,\beta')+e_Z(\alpha,\beta',z)-\nu$, which is below
$a_Z+u+1\le a_Z+2u$ and at least $\kappa_Z(\beta,\nu)\ge a_Z-j$. Also
$i(A;B\mid Z)(\alpha,\beta',z)\le e_Z(\alpha,\beta',z)<4k+1$, that is,
$p(\beta'\mid z)\ge e^{-4k-1}p(\alpha,\beta',z)/p(\alpha,z)$. The single slice $\nu$ therefore has
mass at least $e^{-4k-1}m_Z/(8k+1)\ge e^{-15k/2}$, since $8k+1\le e^{5k/2-1}$ for $k\ge3$.
\end{proof}

\begin{proposition}\label{prop:level}
Under the hypotheses of \cref{sec:tail-densities}, let $u\ge1$ be real and $k\ge3$ a natural number.
Then the probability that $\omega$ is in the $A$-branch and $\fl{L_A}_+=k$ is at most
$(48k+5)e^{-k}+M_k$.
\end{proposition}

\begin{proof}
We first bound the atoms at which a given set of cuts meets an interval $J$ built from $a_X,a_Y$.

\paragraph{Restricted mass.} Let $C\subset\R$ be finite with $\card C\le2^h$, and let $q,t\in\R$ satisfy
$2t+4u\le q$. Write $J=[q-a_Y-2u,\,a_X+2u]$. We show
\[
\Pr\bigl(\mu_\omega>0,\ L_A\ge k,\ C\cap J\ne\emptyset\bigr)\le(h+1)e^{-k}+
\sum_{\alpha,x,y}\frac{p(\alpha,x)p(\alpha,y)}{p(\alpha)}e^{\Rst-v-k}\one_{\{v\ge t\}} .
\]
On a positive atom $e^{L_A}=\sqrt{p(\alpha,x)p(\alpha,y)}/(\ell\,p(x,y,\alpha))$, so on the event
$\mu_\omega\le(e^{-k}/\ell)\,\mu_\omega\,\varphi(x,y,\alpha)/p(x,y,\alpha)$ with
$\varphi=\sqrt{p(\alpha,x)p(\alpha,y)}\,\one_{\{C\cap J\ne\emptyset\}}$. Summing over $\omega$ and using
\cref{sec:facts} and the fact that positive atoms are edges, the probability is at most
$(e^{-k}/\ell)\sum_\alpha\sum_{x,y}M_{xy}\varphi(x,y,\alpha)$. Terms with $p(\alpha)=0$ vanish. For
$p(\alpha)>0$ the vectors $f_x=\sqrt{p(\alpha,x)/p(\alpha)}$ and $g_y=\sqrt{p(\alpha,y)/p(\alpha)}$
are unit vectors, and $\sum_{x,y}M_{xy}\varphi=p(\alpha)\sum_{x,y}(U_{xy}+\rho)f_xg_y\one_{\{C\cap
J\ne\emptyset\}}$. \Cref{lem:cuts} with $V=U$, $c_x=a_X+2u$ and $d_y=q-a_Y-2u$ bounds the $U$ part by
$(h+1)\ell$. In the $\rho$ part the mask gives $a_X+a_Y\ge q-4u$, hence $v\ge t$; where
$p(\alpha,x),p(\alpha,y)>0$, the relations $e^{2v}=mnf_x^2g_y^2$ and $\rho=\sigma/\sqrt{mn}$ give
$\rho f_xg_y=\ell f_x^2g_y^2e^{\Rst-v}$, and the other entries vanish. Multiplying by $e^{-k}/\ell$
and summing over $\alpha$ with $\sum_\alpha p(\alpha)=1$ gives the bound.

\paragraph{The hit.} Take $h=32k$, $q=2(\Rst-k+5u)$ and $t=\Rst-k+3u$, so that $2t+4u=q$ and the last sum
is $M_k$. Since $L_A\ge k$ on the branch, the branch atoms at level $k$ with $C\cap J\ne\emptyset$
have probability at most $(32k+1)e^{-k}+M_k$ whenever $\card C\le2^{32k}$.

\paragraph{The integer mesh.} Suppose $\Rst<16k$, and let $C$ be the set of integers in $[-50k,50k]$; since
$k<2^k$, $\card C=100k+1\le2^{k+7}\le2^{32k}$. Every branch atom at level $k$ hits $C$: put
$z=\max\{q-a_Y-2u,-50k\}$. By the branch facts, $2v\ge2j+2(\Rst-k+6u)\ge q\ge q+1-4u$, so
$z\le a_X+2u-1$ (note $a_X+2u-1\ge u-1\ge0$); and $a_Y\ge-u$ with $u\le\frac25k$ gives $z\le34k$. Hence the integer $\lceil z\rceil$
lies in $C\cap J$, and the bound $(32k+1)e^{-k}+M_k$ proves the proposition in this case.

\paragraph{Lower sections.} From now on $\Rst\ge16k$. For $Z\in\{X,Y\}$, the atoms whose triple $(A,B,Z)$ is admissible with $m_Z<e^{-k}$ have probability at most
$(8k+1)e^{-k}$. Indeed, fix $\alpha,z$ with $p(\alpha,z)>0$ and one of the $8k+1$ possible floors; if
this floor has failures, the failure $\beta_0$ with the largest $b_Z$ has all failures of the floor,
ties included, in its section, so their conditional mass is below $e^{-k}$. Sum over floors, multiply
by $p(\alpha,z)$ and sum over $\alpha,z$. For the other admissible triples \cref{lem:kernel} applies.

\paragraph{Quantile cuts.} For finite $C\subset\R$ put $\iota_C(t)=\card{\{r\in C:r<t\}}+\card{\{r\in
C:r\le t\}}$; it is nondecreasing, odd exactly on $C$, and equal to $2\gamma$ on the $\gamma$th open gap of $C$,
$0\le\gamma\le\card C$, the two outer rays included. Index the points of the kernels $K_x$ by
$\tau=(\beta,x,\nu)$, with weight $w_\tau=p(\beta,x)/(8k+1)$ (total one) and value $\kappa_X(\beta,\nu)$
taken at $z=x$, and
let $N_0=2^{32k}$. Let $F(t)$ and $F^-(t)$ be the weights of the indices with value $\le t$ and $<t$,
and let $C$ be the set of values $c$ with $\fl{N_0F^-(c)}<\fl{N_0F(c)}$. For $c<c'$ in $C$,
$\fl{N_0F(c)}\le\fl{N_0F^-(c')}<\fl{N_0F(c')}$, so $c\mapsto\fl{N_0F(c)}$ injects $C$ into
$\{1,\dots,N_0\}$. If the indices with $\iota_C(\text{value})=2\gamma$ had weight above $1/N_0$, let $t_0\le t_1$
be their least and greatest values; they and the indices below $t_0$ lie at or below $t_1$, so
$\fl{N_0F^-(t_0)}<\fl{N_0F(t_1)}$. The least value $c\in[t_0,t_1]$ with $\fl{N_0F^-(t_0)}<\fl{N_0F(c)}$
lies in $C$, because $F^-(c)$ is $F^-(t_0)$ or $F$ at the preceding value in $[t_0,c)$; then
$\iota_C(c)$ is odd while $\iota_C(t_0)=\iota_C(t_1)=2\gamma$, contradicting monotonicity. With
\[
f_\gamma(x)=K_x\{\iota_C=2\gamma\},\qquad g_\gamma(y)=K_y\{s:\iota_C(q-s)=2\gamma\},
\]
conditioning gives
\[
P_\gamma=\E f_\gamma(X)=\sum_\tau w_\tau\one_{\{\iota_C(\kappa_X(\beta,\nu))=2\gamma\}}\le2^{-32k}\le e^{-16k}.
\]

\paragraph{Missed intervals.} Consider the atoms with $\mu_\omega>0$ at which both triples $(A,B,X)$ and
$(A,B,Y)$ are admissible with masses $m_X,m_Y\ge e^{-k}$, $v-j\ge\Rst-k+6u$, and $C\cap J=\emptyset$.
For $s\in[a_X-j,a_X+2u]$ and $s'\in[a_Y-j,a_Y+2u]$ we have $s+s'\ge2(v-j)\ge q$, so
$q-a_Y-2u\le q-s'\le s\le a_X+2u$ and $[q-s',s]\subseteq J$ misses $C$; hence $s$ and $q-s'$ lie in the
same open gap, $\iota_C(s)=\iota_C(q-s')=2\gamma$ with $\gamma\le\card C$. Expanding the product of the two kernel
masses over pairs of kernel points,
\[
e^{-15k}\le K_x([a_X-j,a_X+2u])\,K_y([a_Y-j,a_Y+2u])\le\Phi(x,y)=\sum_{\gamma=0}^{\card C}f_\gamma(x)g_\gamma(y)
\]
on these atoms, so their probability is at most $e^{15k}\,\E\Phi(X,Y)$. Each kernel point lies in at
most one class and $\sum_\beta p(\beta\mid z)\le1$, so $0\le f_\gamma,g_\gamma\le1$ and
$\sum_\gamma f_\gamma,\sum_\gamma g_\gamma\le1$; put $Q_\gamma=\E g_\gamma(Y)$. By \cref{prop:spectrum}(d), $\ell/\sigma=e^{-\Rst}\le
e^{-16k}$, $f_\gamma^2\le f_\gamma$ and $g_\gamma^2\le g_\gamma$,
\[
\E\Phi(X,Y)\le\sum_\gamma\bigl(P_\gamma Q_\gamma+e^{-16k}\sqrt{P_\gamma Q_\gamma}\bigr)
\le e^{-16k}\Bigl(\sum_\gamma Q_\gamma+\bigl(\textstyle\sum_\gamma P_\gamma\bigr)^{1/2}\bigl(\sum_\gamma Q_\gamma\bigr)^{1/2}\Bigr)
\le2e^{-16k},
\]
and the probability is at most $2e^{-k}$.

\paragraph{Addition.} By the branch facts, a branch atom at level $k$ has both triples admissible. Either
$C\cap J\ne\emptyset$, or one of the two section masses is below $e^{-k}$, or it is one of the atoms
just treated. The four costs add to
$(32k+1)e^{-k}+M_k+2(8k+1)e^{-k}+2e^{-k}=(48k+5)e^{-k}+M_k$.
\end{proof}

\subsection{Summing the levels}\label{sec:tail-sum}

\begin{proposition}\label{prop:tail}
Under the hypotheses of \cref{sec:tail-densities}, for every real $u\ge1$, with $k_u=\fl{\frac72u}$
and $d=(1-e^{-1})^{-1}$,
\[
\Pr\bigl(D>G+8u\bigr)\le9e^{-u}+2de^{-k_u}\Bigl(48k_u+5+\frac{48}{e-1}\Bigr)+4e^{-3u},
\]
and the right-hand side is at most $13e^{-u}$ if $u\ge\frac{13}5$.
\end{proposition}

\begin{proof}
Only finitely many levels occur on the $A$-branch, and each satisfies $k\ge3$ and $k\ge k_u$ by
the branch facts; sum \cref{prop:level} over them. For the first terms put $x=e^{-1}$, so that
$1/(1-x)=d$ and $x/(1-x)=1/(e-1)$; writing $k=k_u+i$,
\[
\sum_{k\ge k_u}(48k+5)e^{-k}=x^{k_u}\sum_{i\ge0}(48k_u+5+48i)x^i=de^{-k_u}\Bigl(48k_u+5+\frac{48}{e-1}\Bigr).
\]
For the second terms fix $\alpha,x,y$ and put $c=\Rst-v(\alpha,x,y)$; the varying factor is
$e^{c-k}\one_{\{k\ge c+3u\}}$. Its sum over $k$ starts at $k_0\ge c+3u$ and is at most
$e^{c-k_0}/(1-e^{-1})\le2e^{-3u}$. The weights $p(\alpha,x)p(\alpha,y)/p(\alpha)$ have sum
$\sum_\alpha p(\alpha)\le1$ by marginalisation, so $\sum_kM_k\le2e^{-3u}$, and the $A$-branch has
probability at most $de^{-k_u}(48k_u+5+48/(e-1))+2e^{-3u}$.

The \emph{$B$-branch} is the $A$-branch of the pair $(B,A)$ in place of $(A,B)$, and the same bound
applies to it. As $D$, $i(A;B)$ and $i(A;B\mid Z)$ are symmetric in $A,B$, the following holds. Let
$\mu_\omega>0$ and $D>G+8u$, and suppose none of the nine densities
\[
j,\ i(X;Y\mid A),\ i(X;Y\mid B),\ i(A;B\mid X),\ i(A;B\mid Y),\ a_X,\ a_Y,\ b_X,\ b_Y
\]
is below $-u$. Then $\omega$ is in the $A$-branch if $L_B\le L_A$ and in the $B$-branch otherwise.
Adding nine lower tails and two branches gives the bound.

Let $u\ge\frac{13}5$. Then $k_u\ge9$ and $u<\frac27(k_u+1)$, so
$e^{-k_u}=e^{(2-5k_u)/7}e^{-2(k_u+1)/7}\le e^{(2-5k_u)/7}e^{-u}$. Induction gives
$(48i+34)e^{(2-5i)/7}\le466e^{-6}$ for every natural $i\ge9$. With $d\le\frac85$, $48/(e-1)\le29$,
$e^{-6}\le\frac1{400}$ and $e^{-3u}\le e^{-5}e^{-u}\le e^{-u}/143$, the bound is at most
$(9+\frac{16}5\cdot\frac{466}{400}+\frac4{143})e^{-u}\le13e^{-u}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:ingleton}]
First let $S,T$ be finite and $\ell$ as in \cref{sec:tail-densities}, and put $a=\frac{13}5$, so
that $\log13\le a$. With $\zeta=\pos{D-G}$, $\Delta=\E D\le G+\E\zeta$; for $0<h\le1$, bounding
$\Pr(\zeta>8hr)$ by $1$ for $r<r_0=\lceil a/h\rceil$ and by $13e^{-hr}$ for $r\ge r_0$
(\cref{prop:tail} with $u=hr\ge a$) gives, as $13e^{-a}\le1$,
$\E\zeta\le8hr_0+8h\cdot13e^{-hr_0}/(1-e^{-h})\le8(1+a)+16h$, and $h\to0$ gives
$\Delta\le G+8(1+\frac{13}5)=G+\frac{144}5$.

Now let $S,T$ be arbitrary. The map $A'(\omega)=\{\omega'\in\Omega:A(\omega')=A(\omega)\}$ takes values
in the finite set of subsets of $\Omega$, and $A'(\omega)=A'(\omega')$ if and only if
$A(\omega)=A(\omega')$. By \cref{sec:facts} every entropy in $\Delta$ is unchanged when $A$ is
replaced by $A'$; as $\Delta(X,Y;A,B)=\Delta(X,Y;B,A)$, the same holds for $B$. So we may assume
$S,T$ finite.

By \cref{sec:facts}, $L\ne\emptyset$ and $d_1,d_2>0$, so $\lambda_1=\sigma>0$ by
\cref{prop:spectrum}(a). If $\lambda_2>0$, take $\ell=\lambda_2$, admissible by
\cref{prop:spectrum}(c); then $G=\max\{0,\log(\lambda_2^2/\lambda_1)\}$. If $\lambda_2=0$, the
centred form vanishes by \cref{prop:spectrum}(c), so $\ell=\sqrt\sigma$ is admissible and gives
$g=0$; again $G=0=\max\{0,\log(\lambda_2^2/\lambda_1)\}$, as $\log0=0$. Finally
$\max\{0,\log x\}\le\log\max\{1,x\}$ for $x\ge0$.
\end{proof}

\subsection{Positive information}\label{sec:tail-loss}

The clipping at one in \cref{thm:ingleton} can be removed at the price of a term that depends on
$I(X;Y)$ alone.

\begin{corollary}\label{cor:ingleton}
Let $\Omega$ be a finite set, $L,R,S,T$ sets, $\mu$ a law on $\Omega$, and $X,Y,A,B$ maps from
$\Omega$ to $L,R,S,T$. Then $\Delta(X,Y;A,B)\le I(X;Y)$. If moreover $L,R$ are finite, $E$ is a
relation on $L\times R$, biregular of degrees $d_1,d_2\in\N$, and $(X,Y)$ is a uniform edge of $E$,
then $H(Y\mid X)=\log d_1$, $H(X\mid Y)=\log d_2$, $I(X;Y)=\log(mn/N)$, $e^{-I(X;Y)}=d_2/m$ and
$(1-e^{-I(X;Y)})\max(d_1,d_2)\le\lambda_2^2$; if $\min\{m,n\}>1$, then
$(1-e^{-I(X;Y)})\max(d_1,d_2)\le(N-d_1d_2)/(\min\{m,n\}-1)\le\lambda_2^2$. If in addition $I(X;Y)>0$, then $\lambda_2>0$ and
\[
\Delta(X,Y;A,B)\le\min\Bigl\{I(X;Y),\ \log\frac{\lambda_2^2}{\lambda_1}-\log\bigl(1-e^{-I(X;Y)}\bigr)+\frac{144}5\Bigr\},
\]
and if $0<\varepsilon\le I(X;Y)$, then
$\Delta(X,Y;A,B)\le\log(\lambda_2^2/\lambda_1)+\frac{144}5-\log(1-e^{-\varepsilon})$.
\end{corollary}

\begin{proof}
The three subtracted informations in $\Delta$ are nonnegative (\cref{sec:facts}), so
$\Delta\le I(X;Y)$. By \cref{sec:facts}, $m,n,d_1,d_2>0$, $N=md_1=nd_2$, $H(X)=\log m$,
$H(Y)=\log n$ and $H(X,Y)=H(Y,X)=\log N$, which gives the three entropy values and
$e^{-I(X;Y)}=N/(mn)=\rho$. For $x\in L$, as $M_{xy}^2=M_{xy}$ and $n\rho=d_1$,
$\sum_yU_{xy}^2=d_1(1-2\rho)+n\rho^2=d_1(1-\rho)$; \cref{prop:spectrum}(c) with the indicator of $x$ and
the row $U_{x\cdot}$ bounds this sum $s$ by $\lambda_2\sqrt s$, hence by $\lambda_2^2$, and the columns
give $d_2(1-\rho)\le\lambda_2^2$ in the same way. If $\min\{m,n\}>1$, the squares of the singular values
add up to the trace $md_1=N$ of $MM\tr$, $\lambda_1^2=d_1d_2$, at most $\min\{m,n\}$ singular values are
nonzero and the others are at most $\lambda_2$, so $N-d_1d_2\le(\min\{m,n\}-1)\lambda_2^2$; and
$N-d_1d_2=(1-\rho)md_1=(1-\rho)nd_2$ with $\min\{m,n\}-1<\min\{m,n\}$.

By \cref{prop:spectrum}(a), $0<\lambda_1=\sigma\le\max(d_1,d_2)$. If $I(X;Y)>0$, then
$c=1-e^{-I(X;Y)}\in(0,1]$ and $c\lambda_1\le\lambda_2^2$, so $\lambda_2>0$ and
$\max\{1,\lambda_2^2/\lambda_1\}\le\lambda_2^2/(c\lambda_1)$. Therefore
$\log\max\{1,\lambda_2^2/\lambda_1\}\le\log(\lambda_2^2/\lambda_1)-\log c$, and \cref{thm:ingleton}
together with $\Delta\le I(X;Y)$ gives the minimum. For $0<\varepsilon\le I(X;Y)$ use
$\log(1-e^{-\varepsilon})\le\log(1-e^{-I(X;Y)})$.
\end{proof}

For $n\ge3$ and the relation $x\ne y$ on $\{0,\dots,n-1\}$, every uniform edge $(X,Y)$ for a law $\mu$ has
$\lambda_1=n-1$, $\lambda_2=1$, $e^{-I(X;Y)}=1-\frac1n$ and $\Delta(X,Y;X,Y)=0$, and for all real
$C_2<1$ and $C_3$ some $n\ge3$ and some uniform edge of this relation for a law satisfy
$\log(\lambda_2^2/\lambda_1)-C_2\log(1-e^{-I(X;Y)})+C_3<\Delta(X,Y;X,Y)$.

%% file: sections/flats.tex
This section asks whether $\lambda_1$ in \cref{thm:ingleton} can be replaced by the larger degree
$\max(d_1,d_2)$, and shows that it cannot, even with a loss of the form $C\log H(X,Y,A,B)+D$. The
witnesses are random affine images of products of a three-point configuration, and $A,B$ are two
flats through $X$ with complementary directions.

\begin{theorem}\label{thm:larger-degree}
For $k\in\N$ put $r_k=(4^k-3^k)/(4^k-1)$ and
$P_k=\prod_{i=1}^{k}\bigl(1-2^{-i}\bigr)/\bigl(1-2^{-(k+i)}\bigr)$.
\begin{enumerate}[label=(\alph*)]
\item $r_k\to1$ as $k\to\infty$ in $\N$.
\item Let $k\in\N$ with $k\ge1$. There are sets $L,R,\Omega,S,T$ with $L,R,\Omega$ finite, a
relation $E$ on $L,R$, $d_1,d_2\in\N$, $\mu\colon\Omega\to\R$ and maps $X\colon\Omega\to L$,
$Y\colon\Omega\to R$, $A\colon\Omega\to S$, $B\colon\Omega\to T$ such that $E$ is biregular of
degrees $d_1,d_2$, $\mu$ is a law, $(X,Y)$ is a uniform edge of $E$,
\[
\frac{\lambda_2^2}{\max(d_1,d_2)}=r_k,\quad I(X;Y\mid A)=0,\quad I(X;Y\mid B)=0,\quad
I(X;Y)=k\log\tfrac43,\quad H(X,Y,A,B)\le9k^2\log2,
\]
and $k\log\frac43+\log P_k\le I(X;Y)-I(A;B)$. There are also sets and maps of the same kinds,
with $E$ biregular of degrees $d_1,d_2$, $\mu$ a law and $(X,Y)$ a uniform edge of $E$, that
satisfy the display above and
\[
0<\frac{\lambda_2^2}{\max(d_1,d_2)}\le1,\qquad I(A;B)\le2\log2,\qquad
k\log\tfrac43-2\log2\le\Delta(X,Y;A,B)\le k\log\tfrac43.
\]
\item Let $\varepsilon,C,D\in\R$ with $\varepsilon>0$. There are sets and maps of the kinds listed
in (b) before ``such that'', with $E$ biregular of degrees $d_1,d_2$, $\mu$ a law and $(X,Y)$ a
uniform edge of $E$, such that
\[
\varepsilon\le I(X;Y),\qquad
\log\frac{\lambda_2^2}{\max(d_1,d_2)}+C\log H(X,Y,A,B)+D<\Delta(X,Y;A,B).
\]
There are also sets and maps of these kinds, with the same three properties, such that
$\varepsilon\le I(X;Y)$, $I(X;Y\mid A)=I(X;Y\mid B)=0$,
$0<\lambda_2^2/\max(d_1,d_2)\le1$ and
\[
\log\max\Bigl\{1,\frac{\lambda_2^2}{\max(d_1,d_2)}\Bigr\}+C\log H(X,Y,A,B)+D<\Delta(X,Y;A,B).
\]
\end{enumerate}
\end{theorem}

For $k=1$, $P_1=\frac{1/2}{3/4}=\frac23$, so the lower bound $k\log\frac43+\log P_k$ in (b) is
$\log\frac43+\log\frac23=\log\frac89<0$.

\subsection{Three points in a punctured plane}\label{sec:flats-plane}

Let $P=\{(a,b)\in(\Zm2)^2:ab=0\}=\{00,10,01\}$. For $p\in P$ and a coin
$b\in\{\mathrm{true},\mathrm{false}\}$ let $\delta(p,b)$ be the direction in the table below and
$\ell(p,b)=\{p,\,p+\delta(p,b)\}$.
\[
\begin{array}{c|cc}
p & \delta(p,\mathrm{true}) & \delta(p,\mathrm{false})\\\hline
00 & 10 & 01\\
10 & 10 & 11\\
01 & 01 & 11
\end{array}
\]
The six lines are the three lines $\{00,10\}$, $\{00,01\}$, $\{10,01\}$ of $(\Zm2)^2$ inside $P$,
and the table shows that $\ell(p,b)\subseteq P$, that every line $\ell(p',b')$ through $p\in P$
equals $\ell(p,b)$ for exactly one coin $b$, and that at each $p\in P$ the two directions
$\delta(p,\mathrm{true}),\delta(p,\mathrm{false})$ form a basis of $(\Zm2)^2$.

For $k\in\N$ let $V=(\Zm2)^{2k}$; plane $j<k$ consists of the coordinates $j$ and $k+j$, read by
$\pi_j\colon V\to(\Zm2)^2$, and $\iota_j\colon(\Zm2)^2\to V$ inserts a vector into plane $j$ with
zeros elsewhere. For $\tau\in P^k$ put $v_\tau=\sum_j\iota_j(\tau_j)$; as $\pi_jv_\tau=\tau_j$, the
map $\tau\mapsto v_\tau$ is injective. For coins $c\in\{\mathrm{true},\mathrm{false}\}^k$ with
complementary coins $\bar c$ put $u_j=\iota_j\delta(\tau_j,c_j)$ and
$u'_j=\iota_j\delta(\tau_j,\bar c_j)$. For vectors $w_0,\dots,w_{k-1}$ let
$\langle w\rangle=\{\sum_ja_jw_j:a\in(\Zm2)^k\}$, and for $x\in V$ and $d\subseteq V$ let
$x+d=\{x+e:e\in d\}$. The \emph{product flat} is $F_{\tau,c}=v_\tau+\langle u\rangle$. Since
$\pi_j(v_\tau+\sum_ia_iu_i)=\tau_j+a_j\delta(\tau_j,c_j)$,
\[
v\in F_{\tau,c}\iff\pi_jv\in\ell(\tau_j,c_j)\ \text{for every }j<k.\tag{$\ast$}
\]
Hence every point of a product flat is some $v_{\tau'}$, and $F_{\tau,c}=F_{\tau',c'}$ if and only
if $\ell(\tau_j,c_j)=\ell(\tau'_j,c'_j)$ for every $j$, as $\pi_jF_{\tau,c}=\ell(\tau_j,c_j)$. By the
uniqueness of the coin in each plane, the number of coins $c$ with $F_{\tau,c}=F_{\tau',c'}$ is
therefore $1$ if $v_\tau\in F_{\tau',c'}$ and $0$ otherwise. The basis property in every plane
gives each $v\in V$ a unique expression $v=\sum_ja_ju_j+\sum_jb_ju'_j$. So for every linear
automorphism $f$ of $V$ the families $(fu_j)_j$ and $(fu'_j)_j$ are linearly independent, two
linear automorphisms that agree on all $u_j$ and $u'_j$ are equal, and the sets
$\langle fu\rangle$ and $\langle fu'\rangle$ are \emph{complementary}: both contain $0$ and are
closed under differences, and every $v\in V$ is $e+e'$ for exactly one pair
$e\in\langle fu\rangle$, $e'\in\langle fu'\rangle$.

\subsection{The incidence graph and the sample}\label{sec:flats-sample}

Let $\GL(V)$ be the group of linear automorphisms of $V$. A pair $y=(f,t)\in\GL(V)\times V$ acts by
$y(v)=f(v)+t$, a bijection of $V$ with inverse $y^{-1}(v)=f^{-1}(v-t)$. Put $L=V$,
$R=\GL(V)\times V$ and let $E(x,y)$ hold if $x=y(v_\tau)$ for some $\tau\in P^k$. The sample is
$\Omega=\GL(V)\times V\times P^k\times\{\mathrm{true},\mathrm{false}\}^k$ with $\mu_\omega=1/\card\Omega$,
and at $\omega=(f,t,\tau,c)$
\[
Y=(f,t),\quad X=Y(v_\tau),\quad A=X+\langle fu\rangle,\quad B=X+\langle fu'\rangle,
\]
where $u,u'$ are formed from $\tau,c$ and $fu=(fu_0,\dots,fu_{k-1})$, so $A,B$ take values in the
finite subsets of $V$. By linearity of $f$, $A=Y(F_{\tau,c})$ and
$B=Y(F_{\tau,\bar c})$: two flats through $X$ whose directions are complementary.

\begin{proposition}\label{prop:sample}
Let $k\in\N$ and let $E,\mu,X,Y,A,B$ be as above.
\begin{enumerate}[label=(\alph*)]
\item $E$ is biregular of degrees $d_1=\card{\GL(V)}3^k$ and $d_2=3^k$, and
$N=\card{\GL(V)}4^k3^k$. If $k\ge1$, then $\lambda_2^2/\max(d_1,d_2)=r_k$.
\item $\mu$ is a law, $\card\Omega=\card{\GL(V)}4^k3^k2^k$, $(X,Y)$ is a uniform edge of $E$, and
$I(X;Y)=k\log\frac43$.
\item $I(X;Y\mid A)=0$ and $I(X;Y\mid B)=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) We have $\card V=4^k$ and $\card{P^k}=3^k$. The neighbours $y(v_\tau)$ of a fixed $y$ are
distinct, and $(f,\tau)\mapsto(f,x-f(v_\tau))$ is a bijection from $\GL(V)\times P^k$ onto the
neighbours of $x$; this gives $d_2$, $d_1$ and $N=nd_2$ (\cref{sec:facts}) with
$n=\card{\GL(V)}4^k$. The affine bijections $v\mapsto f_0v+s$ of $V$, with $(f,t)\mapsto(f_0f,f_0t+s)$
on $R$, preserve $E$ and act transitively on ordered pairs of distinct points, since $\GL(V)$ acts
transitively on nonzero vectors. So any two distinct points have the same number $c_0$ of common
neighbours, and counting the pairs of a neighbour $y$ of $x$ and a neighbour of $y$ gives
$d_1+(4^k-1)c_0=d_1d_2$. For $k\ge1$, \cref{prop:spectrum}(b) with $d_2>0$ and $m=4^k>1$ gives
$\lambda_2^2=d_1-c_0=d_1r_k$, and $\max(d_1,d_2)=d_1$.

(b) $\mu$ is positive and sums to $1$. The $\omega$ with $Y=y$ and $X=x$ are the $(y,\tau,c)$ with
$y(v_\tau)=x$ and arbitrary $c$; at most one $\tau$ qualifies, and one does if and only if
$E(x,y)$. So $p(x,y)=2^k/\card\Omega=1/N$ on edges and $0$ elsewhere, and by \cref{sec:facts}
$I(X;Y)=\log4^k+\log(\card{\GL(V)}4^k)-\log N=k\log\frac43$.

(c) Let $C$ be $A$ or $B$, so $C=Y(F_{\tau,\kappa(c)})$ with $\kappa$ the identity or $c\mapsto\bar c$.
We claim that for all $x\in V$, $y\in R$ and finite $a\subseteq V$
\[
\Pr(X=x,\,Y=y,\,C=a)=\one_{x\in a}\cdot\frac{\one_{\{y^{-1}(a)\text{ is a product flat}\}}}{\card\Omega}.
\]
Put $a'=y^{-1}(a)$; then $C=a$ if and only if $F_{\tau,\kappa(c)}=a'$. The count of $\omega$ is the
sum over $\tau$ with $y(v_\tau)=x$ of the number of $c$ with $F_{\tau,\kappa(c)}=a'$. As
$c\mapsto\bar c$ is a bijection, by \cref{sec:flats-plane} this number is $1$ if $a'$ is a product
flat containing $v_\tau$ and $0$ otherwise, and $v_\tau\in a'$ if and only if $x\in a$. If $a'$ is
a product flat and $x\in a$, then $y^{-1}(x)\in a'$ equals $v_{\tau_0}$ for some $\tau_0$, the only
$\tau$ with $y(v_\tau)=x$, and the sum is $1$; otherwise every term vanishes. The claim is a
product of a function of $(x,a)$ and one of $(y,a)$, so the factorisation criterion of
\cref{sec:facts} gives $I(X;Y\mid C)=0$.
\end{proof}

\subsection{What the two flats share}\label{sec:flats-frames}

The directions of $A$ and $B$ are their difference sets, and translates of two complementary
subgroups have exactly one point in common, so the pair $(A,B)$ determines $X$. Nevertheless
$I(A;B)$ does not pay for $X$, because $X$ is uniform on $V$ and independent of the directions;
what remains is the information shared by the two frames of directions,
\[
U=(fu_0,\dots,fu_{k-1}),\qquad U'=(fu'_0,\dots,fu'_{k-1}),
\]
with values in $V^k$, and this is counted by bases. Put
$J_k=\prod_{i=0}^{k-1}(4^k-2^i)$ and $G_k=\prod_{i=0}^{2k-1}(4^k-2^i)$.

\begin{proposition}\label{prop:frames}
Let $k\in\N$ and let $\mu,X,Y,A,B$ be as in \cref{prop:sample}.
\begin{enumerate}[label=(\alph*)]
\item $I(A;B)\le I(U;U')$.
\item $J_k$ is the number of linearly independent $k$-tuples in $V$ and $G_k=\card{\GL(V)}$;
moreover $H(U)\le\log J_k$, $H(U')\le\log J_k$ and $H(U,U')\ge\log G_k$.
\item $I(A;B)\le2\log J_k-\log G_k$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $D=\langle U\rangle$ and $D'=\langle U'\rangle$, so $A=X+D$, $B=X+D'$, and $D,D'$ are
complementary at every $\omega$ by \cref{sec:flats-plane}. They depend only on $z=(f,\tau,c)$, and
for fixed $x$ and $z$ exactly one $t$ gives $f(v_\tau)+t=x$; hence
\[
\Pr(X=x,\,D=d,\,D'=d')=\Pr(D=d,\,D'=d')/\card V\qquad\text{for all }x,d,d'.\tag{$\dagger$}
\]
Let $\mathcal T(d)=\{y+d:y\in V\}$. If $d$ contains $0$ and is closed under differences, then
$x+d=x'+d$ if and only if $x-x'\in d$, and the difference set $\{e-e':e,e'\in x+d\}$ is $d$. If
moreover $d,d'$ are complementary, $a=y+d$ and $b=y'+d'$, write $y'-y=e+e'$ with $e\in d$,
$e'\in d'$; then $x=y+e$ is the only $x$ with $x+d=a$ and $x+d'=b$. Summing $(\dagger)$ over $x$
therefore gives
\[
\begin{aligned}
\Pr(A=a,\,D'=d',\,D=d)&=\card{\{x:x+d=a\}}\,\Pr(D=d,D'=d')/\card V,\\
\Pr(A=a,\,B=b,\,D'=d')&=\one_{\{b\in\mathcal T(d')\}}\sum_d\one_{\{a\in\mathcal T(d)\}}\,
\Pr(D=d,D'=d')/\card V,
\end{aligned}
\]
where in the second line only complementary pairs $d,d'$ contribute. Both are products as in the
factorisation criterion of \cref{sec:facts}, so $I(A;D'\mid D)=0$ and $I(A;B\mid D')=0$. As $D$
and $D'$ are the difference sets of $A$ and $B$, the chain identity of \cref{sec:facts} reads
$I(A;B)=I(D;D')+I(A;D'\mid D)+I(A;B\mid D')=I(D;D')$, and $I(D;D')\le I(U;U')$ by the same
identity for the maps $w\mapsto\langle w\rangle$.

(b) After $i$ linearly independent vectors of $V$, whose span has $2^i$ elements, there are
$4^k-2^i$ choices for the next one; this gives $J_k$ for $k$-tuples and $G_k$ for bases, and bases
correspond to elements of $\GL(V)$. The values of $U$ and $U'$ are linearly independent
(\cref{sec:flats-plane}), so $H(U),H(U')\le\log J_k$. Let $Z=(\tau,c)$. Given $Z$, the frames
$(U,U')$ determine $f$, as a linear automorphism is determined by its values on all $u_j$ and
$u'_j$, and $f,Z$ determine $(U,U')$; so $(U,U',Z)$ and $(f,Z)$ have the same fibres. Each of the
$\card{\GL(V)}3^k2^k$ values of $(f,Z)$ is taken at exactly $4^k$ points, and
$H(Z)\le\log(3^k2^k)$, so by \cref{sec:facts}
\[
H(U,U')\ge H(U,U',Z)-H(Z)=H(f,Z)-H(Z)\ge\log\card{\GL(V)}=\log G_k.
\]
(c) follows from (a), (b) and $I(U;U')=H(U)+H(U')-H(U,U')$.
\end{proof}

\subsection{Closing the estimates}\label{sec:flats-proof}

\begin{proof}[Proof of \cref{thm:larger-degree}]
(a) For $k\ge1$, $r_k=(1-(3/4)^k)/(1-(1/4)^k)$, and the powers tend to $0$.

\emph{The finite product.} For $i<k$ put $a=2^i$ and $b=2^{k-i}$, so $4^k=a^2b^2$ and
$2^{k+i}=a^2b$. Then
\[
(4^k-2^i)\,\frac{1-2^{-(k-i)}}{1-2^{-(2k-i)}}=\frac{a(ab^2-1)(b-1)}{b}\cdot\frac{ab^2}{ab^2-1}
=4^k-2^{k+i}.
\]
The first $k$ factors of $G_k$ form $J_k$ and the last $k$ are the numbers $4^k-2^{k+i}$, $i<k$.
Multiplying the identity over $i<k$ and substituting $i\mapsto k-1-i$ in the product $P_k$ gives
$G_k=J_k^2P_k$ with all factors positive, so $2\log J_k-\log G_k=-\log P_k$.

Since every denominator of $P_k$ lies in $(0,1)$, $P_k\ge B_k=\prod_{i=1}^k(1-2^{-i})$, and
$B_k\ge\frac14+2^{-(k+1)}$ for $k\ge1$ by induction from $B_1=\frac12$, as
$(\frac14+x)(1-x)\ge\frac14+\frac x2$ for $x=2^{-(k+1)}\le\frac14$. Hence
$-\log P_k\le-\log B_k<2\log2$ for $k\ge1$.

(b) Take the data of \cref{prop:sample}, with $S=T$ the set of finite subsets of $V$. The ratio,
the two zeros and $I(X;Y)$ are \cref{prop:sample}, and \cref{prop:frames}(c) with the product
identity gives $I(X;Y)-I(A;B)\ge k\log\frac43+\log P_k$. By \cref{sec:facts},
$H(X,Y,A,B)\le\log\card\Omega$; each factor of $G_k$ is below $4^k$ and $3^k\le4^k$, so
$\card\Omega\le2^{4k^2+5k}\le2^{9k^2}$. The same data satisfy the second clause: the ratio $r_k$
lies in $(0,1]$ as $1\le3^k<4^k$, $I(A;B)\le-\log P_k<2\log2$, $I(A;B)\ge0$, and
$\Delta(X,Y;A,B)=I(X;Y)-I(A;B)$ by the two zeros.

(c) Take the data of the second clause of (b). As $\log\frac43\ge\frac14$,
$\Delta(X,Y;A,B)\ge k\log\frac43-2\log2\ge\frac k4-2$ and $I(X;Y)\ge\frac k4$. The nonnegativity of
conditional entropies gives $I(X;Y)\le H:=H(X,Y,A,B)$, and $H\le9k^2$ as $\log2<1$; so for
$k\ge4$, $0\le\log H\le\log9+2\log k$. Since $0<r_k\le1$, $\log r_k\le\log\max\{1,r_k\}=0$, and both
left-hand sides in (c) are at most $\abs C(\log9+2\log k)+D$. This grows logarithmically in $k$,
while $\frac k4-2$ grows linearly; so every sufficiently large $k$ with $\frac k4\ge\varepsilon$
gives data satisfying both clauses of (c), with the two zeros of (b).
\end{proof}

For the data of \cref{prop:sample} the map $\omega\mapsto(X,Y,A,B)$ is injective, so
$H(X,Y,A,B)=\log\card\Omega=\log G_k+k\log24$ for every $k\in\N$; this equals $(\log_2144)\log2$ at $k=1$, is
at most $(\log_2144)k^2\log2$ for $k\ge1$ and at most $(4+\frac12\log_224)k^2\log2$ for $k\ge2$.
Since $B_k$ decreases to $\prod_{i\ge1}(1-2^{-i})$, moreover
$I(A;B)\le-\log\prod_{i\ge1}(1-2^{-i})$ for every $k\ge1$.

%% file: sections/third.tex

This section bounds from below, for a single extension $W$ of a uniform edge, the sum $T_W$ of
\cref{sec:laws}, and then passes to the supremum $S$ and the infimum $\Ent$ of
\cref{def:extension}.

\begin{theorem}\label{thm:entanglement}
Let $L,R$ be finite sets, $E$ a relation on $L\times R$ and $d_1,d_2\in\N$, and let $E$ be
biregular of degrees $d_1,d_2$. Let $\Omega$ be a finite set, $\mu\colon\Omega\to\R$,
$X\colon\Omega\to L$, $Y\colon\Omega\to R$ and $W$ a map from $\Omega$ to a set. If $\mu$ is a law and $(X,Y)$
is a uniform edge of $E$, then, with $I=I(X;Y)$ and $T_W$ as in \cref{sec:laws},
\[
-3\log\bigl(e^{-I/3}+(\lambda_2/\lambda_1)^{2/3}\bigr)\le T_W,
\]
and if $\lambda_2>0$, then $\min\{I,2\log(\lambda_1/\lambda_2)\}-3\log2\le T_W$.
\end{theorem}

Since every term of $T_W$ is nonnegative (\cref{sec:facts}), the first bound has content only
when $e^{-I/3}+(\lambda_2/\lambda_1)^{2/3}<1$ and the second only when
$\min\{I,2\log(\lambda_1/\lambda_2)\}>3\log2$.

\subsection{The exponent two thirds}\label{sec:third-exponent}

For finite $\Omega$, $\mu\colon\Omega\to\R$ and maps $X,Y,W$ on $\Omega$ put
\[
\Xi_W=H(X,Y,W)+\tfrac13H(W)-\tfrac23H(X,W)-\tfrac23H(Y,W).
\]
Expanding the conditional quantities in $s_W$ by the definitions of \cref{sec:laws}, the
coefficients of $H(X,Y,W)$, $H(W)$, $H(X,W)$ and $H(Y,W)$ in $s_W(1/3,1/3)$ are $1$,
$-\frac23+1=\frac13$, $\frac13-1=-\frac23$ and $-\frac23$. Hence $s_W(1/3,1/3)=\Xi_W$ for every
finite $\Omega$, every $\mu\colon\Omega\to\R$ and all maps $X,Y,W$ on $\Omega$.

For a pair uniformly supported on a bipartite graph whose automorphism group acts transitively on
the edges, Theorem~5.1.A of \cite[p.~17]{Matveev2026Shapes} states $S(\alpha,\beta)=\log\nrm{M}_{p,q}$
for all $\alpha,\beta\in[0,1]$, where $1/p=1-\alpha$, $1/q=1-\beta$ and $\nrm{M}_{p,q}$ is the
largest value of $\abs{\sum_{E(x,y)}f_xg_y}$ for $\nrm{f}_p=\nrm{g}_q=1$.

\begin{proposition}\label{prop:supported}
Let $L,R$ be finite sets and $E$ a relation on $L\times R$, biregular of degrees $d_1,d_2$. Let
$\Omega$ be a finite set, $\mu$ a law on $\Omega$, $X\colon\Omega\to L$ and $Y\colon\Omega\to R$
with $E(X(\omega),Y(\omega))$ whenever $\mu_\omega>0$, and let $W$ be a map from $\Omega$ to a set. Then
\[
\Xi_W\le\log\Bst,\qquad \Bst=\rho\,m^{1/3}n^{1/3}+\lambda_2^{2/3}.
\]
\end{proposition}

\begin{proof}
\emph{From entropies to a bilinear form.} For $\omega\in\Omega$ let $a_\omega$, $b_\omega$,
$c_\omega$ and $\pi_\omega$ be the laws of $(X,W)$, $(Y,W)$, $(X,Y,W)$ and $W$ at their values at
$\omega$; all four are positive when $\mu_\omega>0$. Let
$Q_\omega=a_\omega^{2/3}b_\omega^{2/3}/(c_\omega\pi_\omega^{1/3})$. Each entropy is the mean of
minus the logarithm of its law at the sample point (\cref{sec:facts}); at atoms of positive mass the
logarithms split, and atoms of mass zero contribute nothing, so
$\Xi_W=\sum_\omega\mu_\omega\log Q_\omega$. Some atom has $\mu_\omega>0$ and $Q_\omega>0$ there, so
$\E Q>0$, and concavity of the logarithm gives $\Xi_W\le\log\E Q$. Grouping the atoms by the value
of $(X,Y,W)$ (\cref{sec:facts}), the factor $p(x,y,w)$ cancels against $c_\omega$. Every triple in
$D_{(X,Y,W)}$ has $E(x,y)$ by hypothesis and $w\in D_W$; inserting the factor $M_{xy}=1$ and adding
the remaining nonnegative terms,
\[
\E Q=\sum_{(x,y,w)\in D_{(X,Y,W)}}\frac{p(x,w)^{2/3}p(y,w)^{2/3}}{p(w)^{1/3}}
\le\sum_{w\in D_W}p(w)\sum_{x,y}M_{xy}s_x^{2/3}t_y^{2/3},
\]
where $s_x=p(x,w)/p(w)$ and $t_y=p(y,w)/p(w)$, using $p(w)^{2/3}p(w)^{2/3}=p(w)\,p(w)^{1/3}$. These
are nonnegative with sum $1$, because $\sum_xp(x,w)=p(w)=\sum_yp(y,w)$, and the masses $p(w)$ of
$D_W$ add up to $1$. It therefore suffices to show, for nonnegative $s\colon L\to\R$ and
$t\colon R\to\R$ with $\sum_xs_x=\sum_yt_y=1$,
\[
\text{(1)}\ \ \Bigl\lvert\sum_{x,y}U_{xy}s_x^{2/3}t_y^{2/3}\Bigr\rvert\le\lambda_2^{2/3},
\qquad
\text{(2)}\ \ \sum_{x,y}M_{xy}s_x^{2/3}t_y^{2/3}\le\Bst .
\]

\emph{Interpolation.} For $a\in\R$ and $z\in\C$ let $P(a,z)=\exp((1-z/2)\log a)$ if $a\ne0$ and
$P(0,z)=0$. Each $P(a,\cdot)$ is entire, and for $a>0$, $\abs{P(a,z)}=a^{1-\Re z/2}$. Hence for
$0\le a\le1$ and $\Re z\le1$ we have $\abs{P(a,z)}\le1$, $\abs{P(a,z)}=a$ if $\Re z=0$,
$\abs{P(a,z)}^2=a$ if $\Re z=1$, and $P(a,2/3)=a^{2/3}$; at $a=0$ all four hold as well. Put
$F(z)=\sum_{x,y}U_{xy}P(s_x,z)P(t_y,z)$, an entire function. Every $y$ has $d_2$ neighbours in
$L$, so $d_2\le m$ and $\abs{U_{xy}}\le1$; as $s_x,t_y\le1$, $\abs F\le mn$ on the strip
$0\le\Re z\le1$. On the line $\Re z=0$, $\abs{F(z)}\le\sum_{x,y}s_xt_y=1$. On the line $\Re z=1$,
\cref{prop:spectrum}(c) with $a_x=P(s_x,z)$ and $b_y=P(t_y,z)$ gives
$\abs{F(z)}\le\lambda_2(\sum_xs_x)^{1/2}(\sum_yt_y)^{1/2}=\lambda_2$. The three-lines theorem on
the closed strip, in the form that admits a zero bound on a boundary line, gives
$\abs{F(2/3)}\le1^{1/3}\lambda_2^{2/3}$, and $F(2/3)$ is the real sum in (1). For (2) write
$M_{xy}=U_{xy}+\rho$, so that the sum is
$\sum_{x,y}U_{xy}s_x^{2/3}t_y^{2/3}+\rho\,(\sum_xs_x^{2/3})(\sum_yt_y^{2/3})$. Since
$\sum_xs_x=1$ we have $m>0$, and the weighted inequality of arithmetic and geometric means gives
$s_x^{2/3}(1/m)^{1/3}\le\frac23s_x+\frac1{3m}$; summing over $x$ yields
$\sum_xs_x^{2/3}\le m^{1/3}$, and likewise $\sum_yt_y^{2/3}\le n^{1/3}$. With $\rho\ge0$ and (1)
this proves (2).
\end{proof}

\begin{proof}[Proof of \cref{thm:entanglement}]
Let $\mu$ be a law on $\Omega$ and $X,Y,W$ maps on $\Omega$. Expanding the three terms of $T_W$ by
the definitions of \cref{sec:laws}, and identifying the entropies of tuples that differ only in the
order of their entries, which have the same fibres (\cref{sec:facts}),
\[
T_W=2H(X,Y)-H(X)-H(Y)-3\,\Xi_W .
\]
Now let $E$ be biregular and $(X,Y)$ a uniform edge. By \cref{sec:facts}, $N=md_1=nd_2>0$,
$H(X)=\log m$, $H(Y)=\log n$ and $H(X,Y)=\log N$, and $\lambda_1^2=d_1d_2>0$ by
\cref{prop:spectrum}(a); hence $2H(X,Y)-H(X)-H(Y)=\log(d_1d_2)=2\log\lambda_1$ and $I=\log(mn/N)$.
Put $a=e^{-I/3}$ and $r=(\lambda_2/\lambda_1)^{2/3}$. Then $\lambda_1^{2/3}r=\lambda_2^{2/3}$, and
$\lambda_1^{2/3}a=\rho\,m^{1/3}n^{1/3}$, because with $d_1=N/m$ and $d_2=N/n$ the cubes of both
sides equal $N^3/(mn)^2$. Hence
\[
\log\Bst=\tfrac23\log\lambda_1+\log(a+r).
\]
The support hypothesis of \cref{prop:supported} holds (\cref{sec:facts}), so
$T_W=2\log\lambda_1-3\,\Xi_W\ge-3\log(a+r)$, the first bound. If $\lambda_2>0$, then $r>0$ and
$\log r=-\frac23\log(\lambda_1/\lambda_2)$. If $a\le r$, then $\log(a+r)\le\log2+\log r$ and
$T_W\ge2\log(\lambda_1/\lambda_2)-3\log2$; if $r\le a$, then $\log(a+r)\le\log2-I/3$ and
$T_W\ge I-3\log2$. In both cases $T_W\ge\min\{I,2\log(\lambda_1/\lambda_2)\}-3\log2$.
\end{proof}

\subsection{Optimising over extensions}\label{sec:third-extrema}

\begin{corollary}\label{cor:extrema}
Let $L,R$ be finite sets and $E$ a relation on $L\times R$, biregular of degrees $d_1,d_2$; let
$\mu$ be a law on a finite set $\Omega$, $(X,Y)$ a uniform edge of $E$ for $\mu$ and $I=I(X;Y)$,
and let $S$ and $\Ent$ be as in \cref{def:extension}.
\begin{enumerate}[label=(\roman*)]
\item $S(1/3,1/3)\le\log\Bst$ and $\Ent=2\log\lambda_1-3S(1/3,1/3)$.
\item $\Ent\ge-3\log(e^{-I/3}+(\lambda_2/\lambda_1)^{2/3})$; if $\lambda_2>0$, then
$\Ent\ge\min\{I,2\log(\lambda_1/\lambda_2)\}-3\log2$; if $\lambda_2=0$, then $I=0$ and $\Ent=0$.
\item Let $\alpha,\beta\in\R$. If $\alpha,\beta\ge0$ and $\alpha+\beta\le1$, then
$S(\alpha,\beta)\le\alpha H(X\mid Y)+\beta H(Y\mid X)$. If $\alpha,\beta\ge0$ and
$\alpha+\beta\ge1$, then $S(\alpha,\beta)=\alpha H(X)+\beta H(Y)-I$.
\end{enumerate}
\end{corollary}

\begin{proof}
All extensions have $H(X')=\log m$, $H(Y')=\log n$ and $H(X',Y')=\log N$ (\cref{sec:facts}),
hence the same $I$, $H(X'\mid Y')$ and $H(Y'\mid X')$; the original data form an extension with
any $W$, and the sets of values are nonempty and bounded as stated after \cref{def:extension}.

(i) For every extension, the identity before \cref{prop:supported} and that proposition give
$s_{W'}(1/3,1/3)=\Xi_{W'}\le\log\Bst$, the support hypothesis holding by \cref{sec:facts}; so
$S(1/3,1/3)\le\log\Bst$. The proof of \cref{thm:entanglement} gives
$T_{W'}=2\log\lambda_1-3s_{W'}(1/3,1/3)$ for every extension, so the set of values of $T_{W'}$ is
the image of the set of values of $s_{W'}(1/3,1/3)$ under the decreasing map
$v\mapsto2\log\lambda_1-3v$, and the infimum of the image is the image of the supremum.

(ii) \Cref{thm:entanglement} bounds every $T_{W'}$ from below by the two expressions, which depend
on the extension only through $I$. If $\lambda_2=0$, then $I=0$, since $I>0$ would give
$\lambda_2>0$ by \cref{cor:ingleton}; then $0\le\Ent\le I=0$ by the constant extension
(\cref{def:extension}).

(iii) Expanding by the definitions of \cref{sec:laws} and identifying the entropies of tuples that
differ only in the order of their entries (\cref{sec:facts}), for every extension, written without primes,
\begin{align*}
\alpha H(X\mid Y)+\beta H(Y\mid X)-s_W(\alpha,\beta)
&=\alpha I(W;X\mid Y)+\beta I(W;Y\mid X)+(1-\alpha-\beta)I(X;Y\mid W),\\
\alpha H(X)+\beta H(Y)-I-s_W(\alpha,\beta)
&=(1-\beta)I(W;X\mid Y)+(1-\alpha)I(W;Y\mid X)+(\alpha+\beta-1)I(W;X,Y).
\end{align*}
For $\alpha,\beta\ge0$ with $\alpha+\beta\ge1$ put $\alpha'=\min\{\alpha,1\}$ and
$\beta'=\min\{\beta,1\}$; then $\alpha',\beta'\le1$, $\alpha'+\beta'\ge1$, and the left-hand side
of the second identity at $(\alpha,\beta)$ is its left-hand side at $(\alpha',\beta')$ plus
$(\alpha-\alpha')I(X;W)+(\beta-\beta')I(Y;W)$. In the first identity under its conditions, and in
this expansion, all coefficients are nonnegative, and so are the information quantities
(\cref{sec:facts}); the bounds pass to the supremum, and the constant extension attains the second
(\cref{def:extension}).
\end{proof}

Both parts of (iii) are stated for an arbitrary pair and $\alpha,\beta\ge0$ in
\cite[Proposition~3.4.A]{MatveevRomashchenkoProfiles}.

%% file: sections/lines.tex
This section proves \cref{thm:shape-gap}: on the line-incidence graph of points and labelled binary
hyperplanes of affine lines over a field of characteristic $2$, revealing only the line of the
right vertex gives a shape value at $(\frac25,\frac15)$ that differs from the minimal shape by
exactly $\frac15\log\frac{q^2}{16(q+1)}$, and for every $(\alpha,\beta)$ with
$\min\{1-\alpha-2\beta,\beta,\alpha-\beta\}>0$ the same extension beats every logarithmic
allowance. \Cref{sec:lines-region} records the spectral and entropy tests of the family.

\subsection{One vertical line}\label{sec:lines-vertical}

Let $K$ be a finite field of characteristic $2$ with $Q=\card K$ elements. Fix $b\in K$ and the
vertical line $\{(b,t):t\in K\}$, with label $(\infty,b)$. A right vertex over this line is a
triple $((\infty,b),\varphi,c)$ with $\varphi\colon K\to\Zm2$ additive and nonzero and $c\in\Zm2$;
it is incident to the point $(b,t)$ exactly when $\varphi(t)=c$. Each point of the line is incident
to $Q-1$ right vertices over it, one for each $\varphi$, the bit $c=\varphi(t)$ being forced, and
each pair $(\varphi,c)$ to the $Q/2$ points with $\varphi(t)=c$. Under a uniform edge, with $W$
the line of $Y$, the proof of \cref{thm:shape-gap} turns these counts into $H(X\mid W)=\log q$,
$H(Y\mid W)=\log(2(q-1))$ and $I(X;Y\mid W)=\log2$.

\begin{definition}\label{def:lines}
Let $K$ be a field. A \emph{line label} is a pair $\ell=(a,b)$ with $a\in\{\infty\}\sqcup K$ and
$b\in K$; for $t\in K$ put $P_\ell(t)=(b,t)$ if $a=\infty$ and $P_\ell(t)=(t,at+b)$ if $a\in K$.
A \emph{binary form} is a map $\varphi\colon K\to\Zm2$ with $\varphi(s+t)=\varphi(s)+\varphi(t)$
for all $s,t\in K$ and $\varphi\ne0$. Let $\Hyp K$ be the set of triples $(\ell,\varphi,c)$ of a line
label $\ell$, a binary form $\varphi$ and $c\in\Zm2$. A point $x\in K^2$ and $(\ell,\varphi,c)\in\Hyp K$
are \emph{incident} if there is $t\in K$ with $P_\ell(t)=x$ and $\varphi(t)=c$; incidence is the
\emph{line-incidence relation} on $K^2\times\Hyp K$, and the bipartite graph it defines is the
\emph{line-incidence graph}. For a map $Y$ with values in $\Hyp K$, $\pi_1Y$ denotes its line label.
\end{definition}

Vertical lines are the labels with $a=\infty$. For a finite field $K$, the line-incidence relation
is a relation $E$ as in \cref{def:edge} on the finite sets $L=K^2$ and $R=\Hyp K$, to which
\cref{def:spectral} applies, and $\lambda_1,\lambda_2$ are its singular values.

\begin{theorem}\label{thm:shape-gap}
The following three assertions hold.
\begin{enumerate}[label=(\arabic*)]
\item Let $K$ be a finite field of characteristic $2$, given with an enumeration and decidable
equality, with $Q=\card K\ge4$, and let $q$ be $Q$ as a real number. Incidence between $K^2$ and
$\Hyp K$ is biregular of degrees $Q^2-1$ and $Q/2$ (computed in $\N$), $\lambda_2^2=q^2-q/2$ and
$\lambda_2^2\le q^2-1$. For every finite set $\Omega$, every $\mu\colon\Omega\to\R$ and all maps
$X\colon\Omega\to K^2$ and $Y\colon\Omega\to\Hyp K$ such that $\mu$ is a law and $(X,Y)$ is a
uniform edge, with $W=\pi_1Y$,
\[
I(X;Y)=\log(2q),\qquad H(X,Y)=\log\bigl(q^2(q^2-1)\bigr),
\]
\[
s_W(\tfrac25,\tfrac15)=\smin(\tfrac25,\tfrac15)+\frac15\log\frac{q^2}{16(q+1)}.
\]
\item For all $C,D\in\R$ there are a finite field $K$ of characteristic $2$, given with an
enumeration and decidable equality, with $\card K\ge4$, a finite set $\Omega$, $\mu\colon\Omega\to\R$
and maps $X\colon\Omega\to K^2$, $Y\colon\Omega\to\Hyp K$ such that $\mu$ is a law, $(X,Y)$ is a
uniform edge and, with $W=\pi_1Y$,
\[
\smin(\tfrac25,\tfrac15)+C\log H(X,Y)+D<s_W(\tfrac25,\tfrac15).
\]
\item Let $K$, $Q$, $q$, $\Omega$, $\mu$, $X$, $Y$ and $W$ be as in (1), with $\mu$ a law and
$(X,Y)$ a uniform edge, and let $l=\log q$. Then for all $\alpha,\beta\in\R$
\[
\begin{aligned}
s_W(\alpha,\beta)-\smin(\alpha,\beta)=\min\Bigl\{&(1-\alpha-2\beta)l-\beta\log\bigl(1+\tfrac1q\bigr),\
\beta\log\bigl(2(q-1)\bigr)-(1-\alpha)\log2,\\
&(\alpha-\beta)l-\beta\log\bigl(1+\tfrac1q\bigr)-(1-\beta)\log2\Bigr\},
\end{aligned}
\]
and if $\gamma=\min\{1-\alpha-2\beta,\ \beta,\ \alpha-\beta\}>0$, then
$s_W(\alpha,\beta)-\smin(\alpha,\beta)\ge\gamma l-\log2$. Moreover, without the data fixed above, for all $\alpha,\beta\in\R$ with
$\gamma=\min\{1-\alpha-2\beta,\ \beta,\ \alpha-\beta\}>0$ and all $C,D\in\R$, there are a finite field $K'$ of characteristic $2$, given with an
enumeration and decidable equality, with $\card{K'}\ge4$, a finite set $\Omega'$,
$\mu'\colon\Omega'\to\R$ and maps $X'\colon\Omega'\to K'^2$, $Y'\colon\Omega'\to\Hyp{K'}$ such that
$\mu'$ is a law, $(X',Y')$ is a uniform edge and, with $W'=\pi_1Y'$ and all quantities computed with
$\mu'$, $\smin(\alpha,\beta)+C\log H(X',Y')+D<s_{W'}(\alpha,\beta)$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Binary forms.} The additive maps $K\to\Zm2$, the zero map included, are the
$\Zm2$-linear functionals on $K$ viewed as a vector space over $\Zm2$; the dual space has the
dimension of $K$, hence $Q$ elements, and $Q-1$ of them are binary forms. For $d\ne0$ there is an
additive $\psi$ with $\psi(d)=1$, and $\varphi\mapsto\varphi+\psi$ exchanges the additive maps
with $\varphi(d)=0$ and those with $\varphi(d)=1$, so each set has $Q/2$ elements. With $d=1$ this
shows that $Q$ is even, and deleting the zero map from the first set leaves $Q/2-1$ binary forms
vanishing at $d$. For a binary form $\varphi$ choose $t_1$ with $\varphi(t_1)=1$; translation
$t\mapsto t+t_1$ is an involution exchanging $\{\varphi=0\}$ and $\{\varphi=1\}$, so both have
$Q/2$ elements.

\emph{Incidence counts.} For a label $\ell$ and $x\in K^2$ let $t_\ell(x)$ be the second coordinate
of $x$ if $\ell$ is vertical and the first otherwise; then $t_\ell(P_\ell(t))=t$, so $P_\ell$ is
injective, $x$ lies on $\ell$ exactly when $P_\ell(t_\ell(x))=x$, and $x$ is incident to
$(\ell,\varphi,c)$ exactly when $x$ lies on $\ell$ and $\varphi(t_\ell(x))=c$. The labels through
$x=(x_1,x_2)$ are $(\infty,x_1)$ and $(a,x_2-ax_1)$ for $a\in K$, so there are $Q+1$ of them. Two
distinct points lie on exactly one common label: the vertical one if their first coordinates agree,
and otherwise the one whose slope is the quotient of the differences of the coordinates. Hence:
\begin{itemize}
\item a point is incident to $(Q+1)(Q-1)=Q^2-1$ right vertices, one for each label through it and
each binary form, the bit being forced;
\item $(\ell,\varphi,c)$ is incident to the $Q/2$ points $P_\ell(t)$ with $\varphi(t)=c$;
\item distinct points $x,x'$ on their common label $\ell_0$ have parameters $t\ne t'$, and since
$t+t'\ne0$ in characteristic $2$, their common neighbours are the triples
$(\ell_0,\varphi,\varphi(t))$ with $\varphi(t+t')=0$, of which there are $Q/2-1$;
\item a fixed label lies in $Q(Q-1)$ edges (a parameter and a form, the bit forced), and a fixed
point on a fixed label in $Q-1$ edges.
\end{itemize}
There are $Q^2$ points and $2(Q+1)Q(Q-1)$ right vertices, and $N=Q^2(Q^2-1)$ by
\cref{sec:facts}. Since $Q/2>0$ and $Q^2>1$, \cref{prop:spectrum}(b) with $c=Q/2-1$ gives
$\lambda_2^2=(Q^2-1)-(Q/2-1)=q^2-q/2$, and $q/2\ge1$ gives $\lambda_2^2\le q^2-1$.

\emph{Entropies.} Let $\mu$ be a law and $(X,Y)$ a uniform edge on a finite $\Omega$, put
$W=\pi_1Y$ and $l=\log q$. If $F$ is a map on $K^2\times\Hyp K$ and every edge $(x,y)$ has exactly
$N_F$ edges $(x',y')$ with $F(x',y')=F(x,y)$, then by \cref{sec:facts} the law of $F(X,Y)$ at
$F(X(\omega),Y(\omega))$ is $N_F/N$ whenever $\mu_\omega>0$, and $H(F(X,Y))=\log(N/N_F)$. The
counts above give the fibre sizes $N_F$ and the entropies, with $N=q^2(q+1)(q-1)$:
\[
\begin{array}{lll}
\toprule
\text{variable} & N_F & \text{entropy}\\
\midrule
X & q^2-1 & 2l\\
W & q(q-1) & l+\log(q+1)\\
(X,W) & q-1 & 2l+\log(q+1)\\
Y,\ (Y,W) & q/2 & l+\log(q+1)+\log(q-1)+\log2\\
(X,Y),\ (Y,X),\ (X,Y,W) & 1 & 2l+\log(q+1)+\log(q-1)\\
\bottomrule
\end{array}
\]
Here $(X,Y,W)$ and $(Y,W)$ have the fibres of $(X,Y)$ and $Y$ because $W$ is read from $Y$. By
the definitions of \cref{sec:laws} the table gives $I(X;Y)=l+\log2=\log(2q)$,
$H(X,Y)=\log(q^2(q^2-1))$, and
\[
H(X\mid W)=l,\qquad H(Y\mid W)=\log2+\log(q-1),\qquad I(X;Y\mid W)=\log2,
\]
\[
H(X\mid Y)=l-\log2,\qquad H(Y\mid X)=\log(q+1)+\log(q-1).
\]
Thus, for all real $\alpha,\beta$,
\[
\begin{aligned}
s_W(\alpha,\beta)&=\alpha l+\beta\bigl(\log2+\log(q-1)\bigr)-\log2,\\
\smin(\alpha,\beta)&=\max\bigl\{(2\alpha+\beta-1)l+\beta\log(q^2-1)+(\beta-1)\log2,\
\alpha(l-\log2),\ \beta\log(q^2-1)\bigr\}.
\end{aligned}
\]
At $(\alpha,\beta)=(2/5,1/5)$, five times the three terms of $\smin$ are
$\log(q^2-1)-4\log2$, $2l-2\log2$ and $\log(q^2-1)$. The last is the largest: $\log2\ge0$, and
$l\le\log(q+1)$ and $l\le\log2+\log(q-1)$ give $2l-2\log2\le\log(q^2-1)$. Subtracting
$5\smin=\log(q+1)+\log(q-1)$ from $5s_W=2l+\log(q-1)-4\log2$ cancels $\log(q-1)$ and leaves
$2l-4\log2-\log(q+1)=\log\frac{q^2}{16(q+1)}$. This proves (1).

The sign of the gap depends on $q$. If $q\in\{4,8,16\}$, then $q^2<16(q+1)$ and
$s_W(\frac25,\frac15)<\smin(\frac25,\frac15)$; if $q\ge32$, then $q^2-16q-16=q(q-16)-16>0$ and
$s_W(\frac25,\frac15)>\smin(\frac25,\frac15)$.

\emph{An arbitrary allowance.} For (2) the competitors are compared with a weaker but uniform
bound: since $\log(q+1)\le l+\log2$ and $l\le\log2+\log(q-1)$, each of the three terms of
$\smin(\frac25,\frac15)$ is at most $s_W(\frac25,\frac15)-l/5+\log2$, so
$\smin(\frac25,\frac15)+l/5-\log2\le s_W(\frac25,\frac15)$ for every law and uniform edge as in (1).
Now let $C,D\in\R$ and $T=40\abs C+10\abs D+10\ge1$, and choose $r\in\N$ with $r>2T^2+2$; then
$r\ge2$. Put $l=r\log2$. From $\frac12<\log2<1$ we get $l\ge T^2$, so $\sqrt l\ge T\ge1$. For
$x>0$, the bound $\log y\le2\sqrt y$ for $y>0$ gives $\log(4x)\le4\sqrt x$. Hence
\[
\abs C\log(4l)+D\le4\abs C\sqrt l+\abs D<\frac l5-\log2,
\]
the last step because $l\ge T\sqrt l$ gives $l/5\ge8\abs C\sqrt l+2\abs D\sqrt l+2\sqrt l$, while
$\sqrt l\ge1>\log2$. Let $K$ be the field with $2^r$ elements; it has characteristic $2$,
$q=2^r\ge4$ and $\log q=l$. Since $N=q^2(q^2-1)>0$, \cref{sec:facts} gives a finite $\Omega$, a
law $\mu$ and a uniform edge $(X,Y)$. By (1), $H(X,Y)=\log(q^2(q^2-1))$, which lies between $1$ and
$\log(q^4)=4l$ because $q^2(q^2-1)\ge240>e$. Therefore
$C\log H(X,Y)\le\abs C\log H(X,Y)\le\abs C\log(4l)$, and
\[
\smin(\tfrac25,\tfrac15)+C\log H(X,Y)+D<\smin(\tfrac25,\tfrac15)+\frac l5-\log2
\le s_W(\tfrac25,\tfrac15).
\]

\emph{The region.} For (3), subtracting each term of $\smin(\alpha,\beta)$ above from
$s_W(\alpha,\beta)$ and using $\log(1+\frac1q)=\log(q+1)-l$ and
$\log(2(q-1))=\log2+\log(q-1)$ gives the three differences, and
$s-\max\{a,b,e\}=\min\{s-a,s-b,s-e\}$. Let $\gamma>0$. Then $\beta>0$, $\alpha>\beta$ and
$\alpha+2\beta<1$, so $0\le\alpha$ and $\beta\le1$. Since $l\ge0$, each of $1-\alpha-2\beta$,
$\beta$ and $\alpha-\beta$ times $l$ is at least $\gamma l$. Moreover $\log(1+\frac1q)\le\log2$,
$l\le\log(2(q-1))$, $\beta\log2\le\log2$ and $\alpha\log2\ge0$. In the first difference this gives
at least $\gamma l-\beta\log2\ge\gamma l-\log2$, in the second $\beta l-(1-\alpha)\log2\ge\gamma l-\log2$, and in
the third $\gamma l-\beta\log2-(1-\beta)\log2=\gamma l-\log2$.

For the last assertion of (3) apply the choice made for (2) to $C'=C/(5\gamma)$ and
$D'=(D+\log2)/(5\gamma)-\log2$: it gives $r\ge2$ with $\abs{C'}\log(4l')+D'<l'/5-\log2$ for
$l'=r\log2$, that is, $\abs C\log(4l')+D+\log2<\gamma l'$. The field $K'$ with $2^r$ elements and a law
$\mu'$ with a uniform edge $(X',Y')$ on it exist as there, with $\log\card{K'}=l'$, and
$C\log H(X',Y')\le\abs C\log(4l')$ as there. With the bound just proved for $K'$,
\[
\smin(\alpha,\beta)+C\log H(X',Y')+D<\smin(\alpha,\beta)+\gamma l'-\log2\le s_{W'}(\alpha,\beta).
\qedhere
\]
\end{proof}

Let $K$, $q$, $\mu$, $X$, $Y$ and $W$ be as in \cref{thm:shape-gap}(1). If $g$ is a map on
$K^2\times(\{\infty\}\sqcup K)\times K$ and $h$ a map on $\Hyp K$ with $g(X,W)=h(Y)$ at every atom
of positive mass, then some map $f$ satisfies $g(X,W)=f(W)$ at every atom of positive mass.

For all real $\alpha,\beta$, $\gamma=\min\{1-\alpha-2\beta,\beta,\alpha-\beta\}\le\frac15$, with
equality if and only if $(\alpha,\beta)=(\frac25,\frac15)$. At this point
$s_W-\smin\ge\frac15\log q-\frac45\log2-\frac15\log\frac54$, with equality if $Q=4$. Along
$\alpha=2\beta$, $s_W(\alpha,\beta)-\smin(\alpha,\beta)-\gamma\log q$ tends to $-\log2$ as $\beta\to0$
from above.

\subsection{Spectral and entropy tests of the family}\label{sec:lines-region}

Let $K$ be as in \cref{thm:shape-gap}(1). The number of edges satisfies $N\ge3$, and
$0<\lambda_2^2\le Q^2-1$ and $\lambda_2^2/(Q/2)=2q-1$, with $Q^2-1$ and $Q/2$ computed in $\N$;
for every law $\mu$ and uniform edge $(X,Y)$, $I(X;Y)>\log2$ and the ratio of the gap of
\cref{thm:shape-gap}(1) to $H(X,Y)$ is $g(q)$, where
$g(x)=\log\bigl(x^2/(16(x+1))\bigr)\big/\bigl(5\log(x^2(x^2-1))\bigr)$; and $g(2^r)\to\frac1{20}$
as $r\to\infty$ through $\N$. The first assertions are read off the proof of \cref{thm:shape-gap}:
$N=q^2(q^2-1)$, $\lambda_2^2=q^2-q/2$, $Q/2$ is $q/2$ in $\R$ because $Q$ is even, and
$I(X;Y)=\log(2q)$. For the limit let $x\ge4$, $l=\log x$, $a=2l-4\log2-\log(x+1)$ and
$b=2l+\log(x^2-1)$; then $g(x)-\frac1{20}=(4a-b)/(20b)$, the bounds
$l\le\log(x+1)\le l+\log2$, $2l-\log2\le\log(x^2-1)\le2l$ and $\log2\le l$ give
$\abs{4a-b}\le20\log2$ and $b\ge3l$, so $\abs{g(x)-\frac1{20}}\le\log2/(3l)$, which is $1/(3r)$
at $x=2^r$ with $r\ge2$ and tends to $0$.

%% file: leanmap.tex
\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{def:edge}] \path{IsBiregular}, \path{edgeCount}, \path{IsUniformEdge}, in \path{B0165/Statements/Main.lean}
\item[\cref{def:spectral}] \path{biadjacency}, \path{singularValue}, \path{centered}, in \path{B0165/Statements/Main.lean}, \path{B0165/Spectral/Centered.lean}
\item[\cref{def:extension}] \path{shapeValues}, \path{entanglementValues}, \path{extensionShape}, \path{extensionEntanglement}, \path{entropy_unit}, \path{shapeValue_unit}, \path{entanglement_unit}, \path{shapeValue_snd}, \path{shapeValue_fst}, \path{mem_shapeValues}, \path{mem_entanglementValues}, \path{shapeValue_le_entropies}, \path{bddAbove_shapeValues}, \path{bddBelow_entanglementValues}, \path{le_extensionShape}, \path{cor_extension_shape_ge}, in \path{P0054/Extrema.lean}
\item[\cref{prop:spectrum}] \path{singularValue_zero_sq}, \path{singularValue_one_sq_of_codegree}, \path{norm_sq_gramMap_le}, \path{gram_onesVec}, \path{norm_sq_gramMap_le_of_sum_eq_zero}, \path{inner_gramMap_eq_codegree}, \path{eigenvalues_zero_eq}, \path{norm_sq_le_eigenvalues_one}, \path{eigenvalues_one_eq_of_split}, \path{centered_sum_eq}, \path{sum_sq_sub_mean_le}, \path{centered_sq_le}, \path{norm_centered_bilinear_le}, \path{abs_sum_centered_le}, \path{IsUniformEdge.sum_mul_mul_le}, \path{blockAdjacency}, \path{blockEigenvalues}, \path{cor_block_eigenvalues}, \path{singleEdge}, \path{cor_block_single_edge}, \path{gramMap}, \path{singularValue_eq}, \path{finrank_euclidean}, \path{apply_eigenvectorBasis_real}, \path{norm_sq_apply_eq_sum}, in \path{B0165/Spectral/Biadjacency.lean}, \path{B0165/Spectral/Eigenvalues.lean}, \path{B0165/Spectral/Centered.lean}, \path{B0165/Spectral/Mixing.lean}, \path{P0054/Block.lean}
\item[\cref{thm:ingleton}] \path{cor_best_constant}, \path{best_constant_bounds}, \path{ingletonDeficit_le_of_bound_sharp}, \path{sum_mul_le_of_tail_const}, \path{log_thirteen_le}, \path{thm_ingleton}, \path{SpectralIngletonConstantError}, \path{spectral_ingleton_constant_error}, \path{ingletonDeficit_comm}, \path{ingletonDeficit_relabel}, \path{max_zero_log_le}, \path{R0409}, in \path{P0054/Constant.lean}, \path{P0054/Theorems.lean}, \path{B0165/Statements/Main.lean}, \path{B0165/Ingleton/ConstantError.lean}, \path{B0165/Verify.lean}
\item[\cref{lem:cuts}] \path{abs_sum_cut_le}, \path{abs_sum_index_lt_le}, \path{abs_sum_rectangle_le}, in \path{B0165/Spectral/Triangular.lean}
\item[\cref{lem:kernel}] \path{exp_le_kernelProb}, \path{eight_mul_add_one_le_exp}, \path{kernelValue}, \path{kernelProb}, \path{IsAdmissible}, \path{lowerSection}, \path{sectionMass}, \path{excessDensity_eq}, \path{condDensity_le_excessDensity}, in \path{B0165/Ingleton/Kernel.lean}
\item[\cref{prop:level}] \path{sum_level_le}, \path{sum_sum_law_eq_one}, \path{integerCuts}, \path{card_integerCuts_le}, \path{exists_integer_cut}, \path{sum_filter_le_add_four}, \path{one_div_two_pow_le}, \path{sum_mul_classMass_le}, \path{sum_fail_le}, \path{abs_sum_cut_le}, \path{exp_geometricRatio}, \path{degree_mul_sqrt_eq}, \path{sum_cut_le}, \path{sum_restriction_le}, \path{lowerSection}, \path{sectionMass}, \path{IsAdmissible}, \path{sum_mass_bad_le}, \path{sum_bad_le}, \path{exp_le_kernelProb}, \path{intervalIndex}, \path{intervalIndex_mono}, \path{intervalIndex_of_mem}, \path{intervalIndex_eq_of_forall}, \path{exists_quantile_cuts}, \path{classMass}, \path{sum_classMass_le}, \path{classMass_le_one}, \path{kernelProb_mul_le}, \path{exists_same_class}, in \path{B0165/Ingleton/Branch.lean}, \path{B0165/Ingleton/Level.lean}, \path{B0165/Spectral/Triangular.lean}, \path{B0165/Ingleton/Restriction.lean}, \path{B0165/Ingleton/Kernel.lean}, \path{B0165/Information/Quantile.lean}, \path{B0165/Ingleton/Gap.lean}
\item[\cref{prop:tail}] \path{cor_sharper_tail}, \path{sum_branch_le_floor}, \path{sum_shift_geometric_le}, \path{tail_const_bound}, \path{decay_bound}, \path{sum_levelMass_le}, \path{sum_filter_le_of_cover}, \path{sum_level_le}, \path{deficitDensity_comm}, \path{pairDensity_comm}, \path{condDensity_comm}, \path{sum_pairDensity_lt_le}, \path{sum_condDensity_lt_le}, in \path{P0054/TailBound.lean}, \path{P0054/Constant.lean}, \path{B0165/Ingleton/Tail.lean}, \path{B0165/Ingleton/Branch.lean}, \path{B0165/Ingleton/Deficit.lean}, \path{B0165/Information/Density.lean}
\item[\cref{cor:ingleton}] \path{cor_deficit_le_info}, \path{cor_uniform_entropies}, \path{sum_centered_row_sq}, \path{sum_centered_col_sq}, \path{row_le_singularValue}, \path{col_le_singularValue}, \path{exp_neg_mutualInfo}, \path{cor_spectral_lower}, \path{singularValue_zero_le_max}, \path{cor_trace_lower}, \path{sum_sq_singularValue}, \path{singularValue_eq_zero_of_card_le}, \path{cor_unclipped_sharp}, \path{cor_unclipped_threshold_sharp}, \path{cor_best_constant}, \path{entropy_pair_comm}, in \path{P0054/Uniform.lean}, \path{P0054/Trace.lean}, \path{P0054/Constant.lean}, \path{B0165/Shape/Entanglement.lean}
\item[\cref{thm:larger-degree}] \path{LargerDegreeIngletonFails}, \path{larger_degree_ingleton_fails}, \path{deficit_sample_finite}, \path{R0410}, \path{thm_larger_degree}, \path{cor_simultaneous}, \path{cor_simultaneous_failure}, \path{sample_flats_info_le}, \path{sample_deficit_eq}, in \path{B0165/Statements/Main.lean}, \path{B0165/Geometry/LargerDegree.lean}, \path{B0165/Verify.lean}, \path{P0054/Theorems.lean}, \path{P0054/Flats.lean}
\item[\cref{prop:sample}] \path{card_affineSpace}, \path{card_configuration}, \path{affineApply_injective}, \path{degree_affineMap}, \path{degree_affinePoint}, \path{isBiregular_imageIncidence}, \path{edgeCount_imageIncidence}, \path{codegree}, \path{codegree_eq_of_ne}, \path{sum_codegree}, \path{codegree_self}, \path{exists_linearEquiv_apply_eq}, \path{exists_ne_affineSpace}, \path{card_affineLinear_pos}, \path{singularValue_ratio_imageIncidence}, \path{card_affineSample}, \path{isLaw_sampleWeight}, \path{law_sampleWeight}, \path{card_sample_fiber_map}, \path{isUniformEdge_sample}, \path{IsPlaneFlat}, \path{card_coins_eq}, \path{card_coins_negate_eq}, \path{image_affineApply_eq_iff}, \path{law_point_map_flat}, \path{condMutualInfo_flat_eq_zero}, \path{mutualInfo_point_map}, \path{condMutualInfo_first_zero}, \path{condMutualInfo_second_zero}, in \path{B0165/Geometry/AffineGraph.lean}, \path{B0165/Geometry/AffineFlats.lean}, \path{B0165/Geometry/AffineSpectrum.lean}, \path{B0165/Geometry/AffineLaw.lean}, \path{B0165/Geometry/AffineInformation.lean}, \path{B0165/Geometry/LargerDegree.lean}
\item[\cref{prop:frames}] \path{firstDirections}, \path{secondDirections}, \path{law_point_directions}, \path{isComplementPair_sample}, \path{mutualInfo_flats_le}, \path{entropy_frame_le}, \path{sampleCoordinates}, \path{entropy_frames_ge}, \path{card_point_choice}, \path{card_choice}, \path{independentCount}, \path{generalLinearCount}, \path{natCard_independent}, \path{card_affineLinear_eq}, \path{mutualInfo_flats_bound}, \path{translate_eq_translate_iff}, \path{card_translate_inter}, \path{differenceSet}, \path{differenceSet_translate}, \path{entropy_congr_ae}, \path{law_translate_triple}, \path{law_translate_pair}, \path{mutualInfo_translate_le}, \path{mutualInfo_comp_comp_le}, in \path{B0165/Geometry/AffineInformation.lean}, \path{B0165/Geometry/FrameCounts.lean}, \path{B0165/Information/Independence.lean}
\item[\cref{thm:entanglement}] \path{SpectralEntanglementBound}, \path{spectral_entanglement_bound}, \path{spectral_entanglement}, \path{entanglement_eq}, \path{entropy_pair_comm}, \path{entropy_triple_rotate}, \path{entropy_triple_swap}, \path{R0411}, \path{thm_entanglement}, in \path{B0165/Statements/Main.lean}, \path{B0165/Shape/Entanglement.lean}, \path{B0165/Verify.lean}, \path{P0054/Theorems.lean}
\item[\cref{prop:supported}] \path{third_shape_le}, \path{sum_law_fst_pair}, \path{sum_biadjacency_rpow_le}, \path{sum_rpow_two_thirds_le}, \path{shapeBound}, \path{complexPower}, \path{differentiable_complexPower}, \path{norm_complexPower}, \path{norm_complexPower_le_one}, \path{norm_complexPower_re_zero}, \path{sq_norm_complexPower_re_one}, \path{complexPower_two_thirds}, \path{interpolant}, \path{abs_centered_rpow_le}, \path{abs_centered_le}, \path{degree_le_card}, \path{norm_centered_bilinear_le}, \path{entropy_eq}, \path{sum_mul_div_law}, \path{law_pos}, \path{law_pos_of_mem}, \path{mem_supportImage}, \path{sum_law}, \path{sum_mul_log_le_log}, in \path{B0165/Shape/ThirdShape.lean}, \path{B0165/Spectral/Interpolation.lean}, \path{B0165/Spectral/Centered.lean}, \path{B0165/Information/Basic.lean}
\item[\cref{cor:extrema}] \path{cor_extension_shape_third}, \path{cor_extension_entanglement_eq}, \path{cor_extension_entanglement_bounds}, \path{cor_extension_entanglement_zero}, \path{cor_extension_shape_lower}, \path{extensionShape}, \path{extensionEntanglement}, \path{le_extensionShape}, \path{extensionEntanglement_le}, \path{entanglement_eq_shape}, \path{two_log_singularValue}, \path{mutualInfo_eq_of_uniform}, \path{lower_triangle_identity}, \path{upper_triangle_identity}, \path{shapeValue_unit}, \path{entanglement_unit}, \path{cor_third_shape}, \path{cor_uniform_entropies}, \path{cor_spectral_lower}, \path{third_shape_le}, \path{R0411}, \path{mutualInfo_nonneg}, \path{condMutualInfo_nonneg}, \path{IsUniformEdge.entropy_fst}, \path{IsUniformEdge.entropy_snd}, \path{entropy_pair_comm}, \path{entropy_triple_rotate}, \path{entropy_triple_swap}, \path{cor_extension_shape_square}, in \path{P0054/Extrema.lean}, \path{P0054/Uniform.lean}, \path{B0165/Shape/ThirdShape.lean}, \path{B0165/Verify.lean}, \path{B0165/Information/Basic.lean}, \path{B0165/Information/Uniform.lean}, \path{B0165/Shape/Entanglement.lean}, \path{P0054/Range.lean}
\item[\cref{def:lines}] \path{linePoint}, \path{IsBinaryForm}, \path{LineHyperplane}, \path{lineIncidence}, in \path{B0165/Statements/Main.lean}
\item[\cref{thm:shape-gap}] \path{UnbalancedExpanderShapeGap}, \path{unbalanced_expander_shape_gap}, \path{R0412}, \path{thm_shape_gap}, \path{cor_line_region_formula}, \path{cor_line_region_bound}, \path{cor_line_region}, in \path{B0165/Statements/Main.lean}, \path{B0165/Shape/UnbalancedExpander.lean}, \path{B0165/Verify.lean}, \path{P0054/Theorems.lean}, \path{P0054/Lines.lean}
\end{itemize}
\end{small}